\documentclass[11pt]{article}

\usepackage[numbers]{natbib}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{xcolor}
\usepackage{array}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{hyperref}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage{enumitem}\usepackage[margin=1in]{geometry}

\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,urlcolor=black,hypertexnames=false}
\allowdisplaybreaks

\newcommand{\paperTitle}{A Three-Query PCP with Soundness Error $2^{-\Omega((\log N)^{2/3})}$}
\newcommand{\paperAuthor}{Zhao Song\thanks{\texttt{magic.linuxkde@gmail.com}. The author would like to thank Josh Alman, Eleanor M. Song, and Lichen Zhang for very helpful discussions.}}

\DeclareMathOperator{\rank}{rank}
\newcommand{\E}{\mathbb E}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{definition}

\begin{document}

\date{December 21, 2026}
\title{\paperTitle}
\author{\paperAuthor}
\maketitle

\begin{abstract}
We construct a perfectly complete PCP for 3-SAT with three nonadaptive queries, logarithmic randomness and polynomial proof length.
For an instance with $n$ variables and $m$ clauses, define $N:=\max\{2,n,m\}$. The soundness error is at most $2^{-\Omega(  (\log N)^{2/3} ) }$ and the verifier reads $O(\log N)$ bits in total.
\end{abstract}
 
\newpage
\tableofcontents
\newpage
\section{Introduction}\label{sec:introduction}

In 1988, Fortnow, Rompel and Sipser~\cite{frs88} characterized multiprover interactive proofs in terms of a randomized verifier with access to a fixed oracle.
Babai, Fortnow and Lund~\cite{bfl91} showed that every language in $\mathrm{NEXP}$ has a two-prover interactive proof.
Building on this work, Babai, Fortnow, Levin and Szegedy~\cite{bfls91} developed transparent proofs that allowed a verifier to check encoded computations in polylogarithmic time.
Feige, Goldwasser, Lov\'asz, Safra and Szegedy~\cite{fglss91} connected the efficiency of proof verification to the hardness of approximating the clique number.

In 1992, Arora and Safra~\cite{as92} introduced the term \emph{probabilistically checkable proof} (PCP) and showed that every language in $\mathrm{NP}$ admits a PCP using $O(\log N)$ random bits and $o(\log N)$ queries on inputs of length $N$.
That year, Arora, Lund, Motwani, Sudan and Szegedy~\cite{almss92} reduced the number of queries to a constant while retaining logarithmic randomness, completing the proof of the PCP theorem.

Bellare, Goldwasser, Lund and Russell~\cite{bglr93} proposed the Sliding Scale Conjecture (SSC) in 1993.
They conjectured that even for soundness error $\epsilon$ as small as an inverse polynomial, a verifier could use a constant number of queries, $O(\log(1/\epsilon))$ bits per answer and $O(\log N)$ random bits.
In 1997, Raz and Safra~\cite{rs97} used a low-degree test on planes to obtain constant-query PCPs with subconstant soundness error.
Arora and Sudan~\cite{as97} obtained a similar result using a test on lines.
In 1999, Dinur, Fischer, Kindler, Raz and Safra~\cite{dfkrs11} presented a construction achieving error $2^{-(\log N)^{1-\eta}}$ with $O_\eta(1)$ queries for each fixed $\eta\in(0,1)$.

In 2008, Moshkovitz and Raz~\cite{mr08} obtained two-query projection PCPs with subconstant soundness error and almost-linear proof length.
Moshkovitz~\cite{m15} later formulated the Projection Games Conjecture, which asks for two-query projection PCPs with $O(\log(1/\epsilon))$ bits per answer and proof length $N^{1+o(1)}\operatorname{poly}(1/\epsilon)$ at error $\epsilon$.

Dinur, Harsha and Kindler~\cite{dhk15} achieved inverse-polynomial soundness error in 2015 with $(\log\log N)^{O(1)}$ queries and $o(\log N)$ bits per answer.
In 2023, Arnon, Chiesa and Yogev~\cite{acy23} achieved error $1/N$ with $O(\log\log N)$ queries in an interactive oracle proof.
Their protocol yields a PCP of length $N^{O(\log\log N)}$ via the standard conversion.

In 2026, OpenAI proved the Unique Games Conjecture with completeness arbitrarily close to one~\cite{o26} and the 2-to-1 Games Conjecture with perfect completeness~\cite{o26b}, both for arbitrarily small fixed soundness error.

\subsection{Our result}\label{subsec:our_results}

We state our result as follows.
\begin{theorem}[Main result, informal version of Theorem~\ref{thm:three_queries}]\label{thm:three_queries_informal}
There exists a uniform polynomial-time PCP verifier for 3-SAT with the following guarantees.
For every instance with $n$ variables and $m$ clauses, define $N:=\max\{2,n,m\}$.
The verifier has perfect completeness, polynomial proof length and soundness error at most $2^{-\Omega( (\log N)^{2/3} ) }$.
The verifier uses $O(\log N)$ fair random bits and reads $O(\log N)$ bits in total in three nonadaptive queries.
 
\end{theorem}

\begin{table}[!ht]
\centering 
\small
\begin{tabular}{|l|l|l|l|l|l|l|}
\hline
Year & Authors & Reference & Queries &  Read & Error & Length \\
\hline
2007 & Moshkovitz, Raz & \cite{mr07} & $7$ & $O(L^{1-\gamma})$ & $2^{-\Omega(L^\gamma)}$ & $N^{1+o(1)}$ \\
2008 & Moshkovitz, Raz & \cite{mr08} & $2$ & $O(L)$ & $L^{-a}$ & $N^{1+o(1)}$ \\
2011 &  Dinur, Fischer, Kindler, Raz, Safra  & \cite{dfkrs11} & $O(1/\eta)$ & $O_\eta(T)$ & $2^{-\Omega_\eta(T)}$ & $N^{O_\eta(1)}$ \\
2014 & Dinur, Steurer & \cite{ds14} & $2$ & $O_B(\sqrt L)$ & $L^{-B}$ & $N^{O_B(1)}$ \\
2015 & Dinur, Harsha, Kindler & \cite{dhk15} & $H^{O(1)}$ & $L H^{O(1)}$ & $N^{-c}$ & $N^{O(1)}$ \\
2023 & Hirahara, Moshkovitz & \cite[Cor.~2]{hm23} & $O(1)$ & $O(L^{2/3})$ & $2^{-\lceil L^{2/3}\rceil}$ & $N^{O(1)}$ \\
2023 & Hirahara, Moshkovitz & \cite[Cor.~3]{hm23} & $H^{O(1)}$ & $L H^{O(1)}$ & $N^{-c}$ & $N^{O(1)}$ \\
2023 & Arnon, Chiesa, Yogev & \cite{acy23} & $O(H)$ & $O(LH)$ & $1/N$ & $N^{O(H)}$ \\
2025 & Bafna, Minzer, Vyas, Yun & \cite{bmvy25} & $2$ & $O_\delta(1)$ & $\delta$ & $NL^{C_\delta}$ \\
2026 & Gay, Jeronimo & \cite{gj26} & $O(1)$ & $O(1)$ & $1/2$ & $O(NL)$ \\
\hline
2026 & This paper & Theorem~\ref{thm:three_queries_informal} & $3$ & $O(L)$ & $2^{-\lceil L^{2/3}\rceil}$ & $N^{O(1)}$ \\
\hline
\end{tabular}
\caption{Upper bounds for PCPs with perfect completeness. Read notes total bits read. Length is in
symbols, and total bits read is the sum of the answer lengths in one run.
Here $L:=\lceil\log(4N)\rceil$, and
$H:=\lceil\log L\rceil$. The two Moshkovitz--Raz bounds hold for some
constants $\gamma\in(0,1)$ and $a>0$, respectively. In the 2011 row,
$T:=L^{1-\eta}$ for any fixed $\eta\in(0,1)$, with the query bound
from Dinur, Harsha and Kindler~\cite[Thm.~1.5]{dhk15}. In the 2014 row,
$B>0$ is arbitrary and fixed. The constant $c>0$ can vary by row,
and $C_\delta$ depends only on the fixed error $\delta\in(0,1)$.
The Gay--Jeronimo bound uses a circuit of $O(N)$ gates and wires for 3-SAT.
 }
\label{tab:ssc_comparison}
\end{table}

\section{Preliminaries}\label{sec:preliminaries}

\begin{definition}[A nonadaptive PCP]\label{def:nonadaptive_pcp}
A proof is a fixed collection of cells indexed by addresses.
A verifier uses a uniformly random bit string, called its tape, to
choose a list of addresses from the input before reading any answer.
It reads one symbol at each address and applies a deterministic
predicate to the input, the tape and the answers. Different roles may
use different fixed symbol widths. The total number of bits read is
the sum of these widths. Perfect completeness means that some proof
for each positive input is accepted on every tape. Soundness error
at most $\epsilon$ means that on a negative input every proof is
accepted on at most an $\epsilon$ fraction of tapes.
\end{definition}

\begin{definition}[Fields and polynomials]\label{def:field_power}
All logarithms are to base two. Write $\mathbb F_q$ for a field of order $q$.
For $K=\mathbb F_{q^h}$ and $i\in\mathbb Z$, write $[i]$ for the $i$th iterate of the automorphism $x\mapsto x^q$ of $K$, acting entrywise on vectors and matrices. Negative iterates apply only to field constants. For $i\ge0$ and a polynomial $P$, define $P^{[i]}:=P^{q^i}$, raising the variables as well as the coefficients. Degrees are total degrees unless specified otherwise. A formal polynomial identity is equality of coefficients. We use the trace $\operatorname{Tr}_{K/\mathbb F_q}(x):=\sum_{i=0}^{h-1}x^{[i]}$ and abbreviate it by $\operatorname{Tr}$ when the fields are clear.
\end{definition}

\begin{definition}[Agreement on graph lines]\label{def:graph_line}
For a field $K$ and vectors $X,Y$ of the same dimension over $K$, a graph line is the map $t\mapsto(t,X+tY)$.
A uniform graph line uses independent uniform $X,Y$. A degree-$b$ label is a polynomial of degree at most $b$ in $t$, fixed for the line before choosing $t$. The agreement of two functions on a finite set is the fraction of inputs on which they coincide.
\end{definition}

\begin{definition}[Verifier parameters]\label{def:verifier_parameters}
For a 3-SAT instance with $n$ variables and $m$ clauses, let $N:=\max\{2,n,m\}$. Define
\[
   L:=\lceil\log(4N)\rceil,\qquad w:=\lceil L^{2/3}\rceil.
\]
\end{definition}

\begin{lemma}[Line versus point]\label{lem:line_point}
Let $F$ be a finite field of size $q$, let $r,b\ge1$ be integers and let $g:F^{1+r}\to F$.
For each affine line $\lambda$ in $F^{1+r}$, fix a function $p_\lambda:\lambda\to F$ given by a polynomial of degree at most $b$ in an affine parameter on $\lambda$.
Choose $\lambda$ uniformly among all affine lines and $x$ uniformly on $\lambda$.
There is an absolute constant $C$ such that
\[
  \Pr_{\lambda,x}[g(x)=p_\lambda(x)]
  \le \max_{\deg P\le b}\Pr_z[g(z)=P(z)]+C(b/q)^{1/3},
\]
where $z$ is uniform on $F^{1+r}$ and the maximum is over $P\in F[X_0,\ldots,X_r]$ of total degree at most $b$.
\end{lemma}
\begin{proof}
Since every line contains $q$ points, the pair $(\lambda,x)$ is uniform over all incident pairs.
Theorem~1.1 of Dao, Kominers, Thaler and Zheng~\cite{dktz26} in dimension $1+r\ge2$ gives a polynomial $P$ of total degree at most $b$ whose agreement with $g$ is at least $\Pr_{\lambda,x}[g(x)=p_\lambda(x)]-C(b/q)^{1/3}$.
Taking the maximum over $P$ gives the claim.
\end{proof}

\section{A three-query PCP Proof}\label{sec:matrix_verifier}
\subsection{The main result}\label{subsec:matrix_main}
\begin{theorem}[Formal version of Theorem~\ref{thm:three_queries_informal}]\label{thm:three_queries}
There exists a uniform polynomial-time PCP verifier for 3-SAT with the following guarantees.
For every instance with $n$ variables and $m$ clauses, define $N:=\max\{2,n,m\}$.
The verifier has perfect completeness, polynomial proof length and soundness error at most $2^{-\Omega( (\log N)^{2/3} ) }$.
The verifier uses $O(\log N)$ fair random bits and reads $O(\log N)$ bits in total in three nonadaptive queries.
 
\end{theorem}
\begin{proof}
Let $L$ and $w$ be as in Definition~\ref{def:verifier_parameters}. We prove the explicit soundness bound $2^{-w}$ in Table~\ref{tab:ssc_comparison}.
For sufficiently large $N$ and a nonempty formula with no empty clause, use the parameters and public equations of Lemma~\ref{lem:fields}. First sample $k$ independent ideal triples of Lemma~\ref{lem:uniform_triples}. For each triple with matrix $W_j\in K^{\ell\times\ell}$ write $U_{2,j}$ for the first two columns of its left factor and $V_{2,j}$ for the last two of its right factor. Use one uniform two by two matrix $C$ over $K$ for all $k$ matrices. The public graph line has matrix coordinates
\begin{equation}\label{eq:public_line}
         M_j(t):=W_j+t U_{2,j} C (V_{2,j}^{[-1]})^\top,\qquad 1\le j\le k.
\end{equation}
Take the slot coordinate equal to $t$ and use independent uniform affine functions of $t$ for the other $\ell+2c+2$ extra coordinates. Sample $t$ uniformly from $K$, independently of the line. Ask the first table for the 24 field elements at the public point. Only that point is in its address. Require the public equations of Theorem~\ref{thm:sat_equations} there.

Use Theorem~\ref{thm:polynomial_comparison} for the two other queries, with the public graph line as their common index. Use $K$ in both field roles, extension degree one, generator zero, one block of 24 values, argument $t$, degree cutoff $M_0$ and digit base $H$. The parameters of Section~\ref{sec:comparison} are local. Its digit count $n$ equals $\nu$ of Lemma~\ref{lem:fields}. For a fixed line its first answer function is the public table evaluated on that line. The line index is supplied only to the two auxiliary tables. The inner time is independent of $t$. Require the comparison as well. The honest polynomials from Theorem~\ref{thm:sat_equations} restrict to degree below $M_0$ along every line, giving perfect completeness by Theorem~\ref{thm:polynomial_comparison}.

Fix an arbitrary proof on a false instance. For each public line apply Eq.~\eqref{eq:joint_comparison} with the public equations as additional event. The maximizing polynomials there have degree at most $D_0$ and can be fixed separately on each line. The probability of matching all of them while satisfying the equations is $O(Q^{-1/200000})$ by Lemma~\ref{lem:public_check_soundness}. In Eq.~\eqref{eq:joint_comparison} the extension degree is one, the field size is $Q$ and $b=2(\nu+1)$. Thus the additive error is
\[
   O(((\nu+1)/Q)^{1/3})+4(\nu+1)/Q=O(Q^{-1/200000}),
\]
where the last step follows from $\nu=O(L^{1/3})$ and $P=\log Q\ge 2^{21}w$ by Lemma~\ref{lem:fields}. Hence the ideal error is $O(Q^{-1/200000})$.

By Lemmas~\ref{lem:efficient_sampler} and~\ref{lem:cost}, the implementation preserves perfect completeness and adds error $O(kq^{-h+2\ell})=O(Q^{-1/2})$. For an absolute constant $C_*$ and all sufficiently large $N$, the total error is bounded by
\[
   C_* Q^{-1/200000}=C_*2^{-P/200000}
                \le C_*2^{-2^{21}w/200000}\le 2^{-w}.
\]
The last step holds since $2^{21}/200000>1$ and $w\to\infty$. Since $w\ge(\log N)^{2/3}$, this proves the claimed soundness. Lemma~\ref{lem:cost} gives the required bounds on randomness, answer lengths and proof length because $L=\Theta(\log N)$. For bounded smaller instances, formulas without clauses and formulas containing an empty clause, decide directly while reading three fixed bits.
\end{proof}

\begin{lemma}\label{lem:fields}
Let $N,L,w$ be as in Definition~\ref{def:verifier_parameters}. For sufficiently large $N$ define
\[
\begin{aligned}
 u_0&:=\lceil w^2/L\rceil +\lceil \log L\rceil , &
 \ell&:=\lceil w/u_0\rceil ,&
 k&:=\lceil (L+3)/(\ell^2u_0)\rceil ,\\
 q&:=2^{u_0}, & g&:=2^{\lceil \log(2\ell+1)\rceil },& h&:=2^{20}g,\\
 Q&:=q^h,& K&:=\mathbb F_Q,& P&:=\log Q .
\end{aligned}
\]
Define $s:=8$, $c:=2$ and $C_0:=10$. Use Theorem~\ref{thm:sat_equations} with $S=\mathbb F_q$, $B=q$, $d=k\ell^2$ and $a=\ell$. Arrange the first $d$ coordinates in $k$ matrices, each of size $\ell\times\ell$, with a separate block for each column. There are $\ell+2c+3$ further coordinates. Define
\[
 \begin{aligned}
 M_0&:=16(k\ell^2+\ell+c+1)(q-1)+1,&
 H&:=2,\\
 \nu&:=\lceil \log M_0\rceil ,&
 D_0&:=\nu(M_0-1).
 \end{aligned}
\]
All parameters, fields and public equations are computable in polynomial time. We have
\[
\begin{gathered}
 L+3\le k\ell^2u_0\le3L,\qquad \ell=\Theta(L^{1/3}),\qquad k=O(1),\\
 2^{21}w\le P=O(w),\qquad D_0+1\le q^{C_0},\qquad \nu=O(L^{1/3}),\\
 (k\ell+\nu H)P=O(L).
\end{gathered}
\]
\end{lemma}
\begin{proof}
Since $w=\lceil L^{2/3}\rceil$, we have $u_0=\Theta(L^{1/3})$, $\ell=\Theta(L^{1/3})$ and $\ell u_0=w+O(u_0)$. Thus $\ell^2u_0=\Theta(L)$ and
\[
       \ell^2u_0\le w^2/u_0+2w+u_0\le (1+o(1))L .
\]
Rounding up in $k$ now gives $k=O(1)$ and $L+3\le k\ell^2u_0\le L+3+\ell^2u_0\le 3L$ for sufficiently large $N$.
Relabel the occurring variables consecutively and retain the original size bound $N$. We have $16N\le q^{k\ell^2}\le N^{O(1)}$ and $q^c\ge 2k\ell^2+1$ since $q\ge2L$. This verifies the size hypotheses of Theorem~\ref{thm:sat_equations}.

Since $2\ell+1\le g<4\ell+2$, we obtain the two bounds on $P=2^{20}gu_0$ and $k\ell P=O(k\ell^2u_0)=O(L)$. Also $M_0=O(Lq)$, so $\nu=O(\log L+u_0)=O(L^{1/3})$ and $D_0+1\le q^{C_0}$ for large $N$. Since $H=2$, we have $\nu HP=O(L^{1/3}w)=O(L)$.

All roundings can be implemented by integer comparisons. Enumeration of monic polynomials and trial factors constructs first the degree-$u_0$ field extension of $\mathbb F_2$ and then the degree-$h$ extension of $\mathbb F_q$ in $2^{O(P)}$ time. This is polynomial in $N$. The public equations are computable in polynomial time by Theorem~\ref{thm:sat_equations}.
\end{proof}

\subsection{Sampling and proof addresses}
\begin{lemma}\label{lem:uniform_triples}
Use the uniform law on triples
\begin{equation}\label{eq:defect}
     W\in K^{\ell\times \ell},\quad L_*,R_*\in K^{\ell\times 2s},
                       \qquad W-W^{[1]}=L_* R_*^\top .
\end{equation}
It is invariant under $(L_*,R_*)\mapsto(L_*G^{-1},R_*G^\top)$ for fixed invertible $G$ over $K$. Except with probability $O(q^{-h+2\ell})$, the entries of the first column of $L_*$ are linearly independent over $\mathbb F_q$, and likewise for the first column of the last $s$ columns of $R_*$.
\end{lemma}
\begin{proof}
The change of basis preserves the product and is invertible. The image of $x\mapsto x-x^q$ is exactly the trace-zero subspace over $\mathbb F_q$ by telescoping, trace nondegeneracy and the $q$-element kernel.

Write $L_*=(U,T)$ and $R_*=(S,V)$. For independent uniform factors fixed at $U,V$, the map
\[
            (S,T)\longmapsto\operatorname{Tr}(US^\top+TV^\top)
\]
is linear over $\mathbb F_q$. Its annihilator under the entrywise pairing is the space of base-field matrices $H$ with $U^\top H=0$ and $HV=0$, by nondegeneracy of the trace pairing. If the dimensions of the base-field kernels of $U^\top,V^\top$ are $d_U,d_V$, respectively, this space has dimension $d_Ud_V$, by taking bases in each kernel. Thus conditioning on zero biases the law of $U,V$ by $q^{d_Ud_V}$ divided by a normalization at least one.

Let $d'$ be the dimension of the space of linear relations over $\mathbb F_q$ on the entries of the first column of $U$. Before conditioning, $\Pr[d'\ge j]\le q^{j\ell-jh}$ by counting ordered independent systems of $j$ relations. Since $d_U\le d'$ and $d_V\le \ell$, the conditional probability of $d'>0$ is at most
\[
             \sum_{j=1}^\ell q^{j\ell-jh}q^{j\ell}=O(q^{-h+2\ell}).
\]
The same argument holds for $V$. Each admissible pair has the same number of solutions for $W$, proving the assertion for the triple.
\end{proof}

\begin{lemma}\label{lem:efficient_sampler}
There is a polynomial-time sampler for triples satisfying Eq.~\eqref{eq:defect} using $4s\ell P$ fair bits. Its law differs from the uniform triple of Lemma~\ref{lem:uniform_triples} by $O(q^{-h+2\ell})$ in total variation.
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:uniform_triples} write $L_*=(U,T)$ and $R_*=(S,V)$. First choose $U,V$ independently uniformly with $2s\ell P$ bits. Call the pair good if the two independence conditions in that lemma hold. On a bad pair consume the remaining bits and return the all-zero triple.

For a good pair the two kernel dimensions $d_U,d_V$ vanish. Thus the trace map in Lemma~\ref{lem:uniform_triples} is onto, its kernel has dimension $2s\ell h-\ell^2$ over $\mathbb F_q$, and every good pair has the same number of completions. Use a basis obtained by deterministic elimination to sample $(S,T)$ uniformly in this kernel. Solve Eq.~\eqref{eq:defect} for one $W$ by elimination and add an independent uniform matrix over $\mathbb F_q$. This samples every completion with the same probability. The two steps together use exactly
\[
                  (2s\ell h-\ell^2)u_0+\ell^2u_0=2s\ell P
\]
additional bits. All systems have polynomial dimension and are given by field operations including the $\mathbb F_q$-linear Frobenius map.

The good conditional laws agree. The probability of a bad pair is $O(q^{-h+\ell})$ before conditioning on the trace equations, by the union bound on first-column relations, and $O(q^{-h+2\ell})$ in the ideal law by Lemma~\ref{lem:uniform_triples}. Their sum bounds total variation.
\end{proof}

\begin{lemma}\label{lem:cost}
With the sampler of Lemma~\ref{lem:efficient_sampler}, the verifier of Theorem~\ref{thm:three_queries} runs in polynomial time, uses $O(L)$ fair random bits and reads $O(L)$ bits in total in three nonadaptive queries to a proof of $2^{O(L)}$ bits. This implementation preserves perfect completeness and increases the soundness error by at most $O(kq^{-h+2\ell})$.
\end{lemma}
\begin{proof}
The $k$ samplers, four coefficients of $C$, affine coordinates, outer time and comparison of Theorem~\ref{thm:polynomial_comparison} together use
\[
        P(4sk\ell+4+2(\ell+2c+2)+1+2(25+\nu(H-1))+26)=O(L)
\]
fair bits, by Lemma~\ref{lem:fields}. The three answers have $24P$, $P$ and $2(\nu+1)P$ bits, respectively. Their total length is $(27+2\nu)P=O(L)$ by Lemma~\ref{lem:fields}. We give an explicit indexing of the tables.

For a matrix $D$ of bounded rank, scan the columns in order, retaining a column when independent of all retained columns. Record the rank, the resulting basis and the coordinates of all columns in that basis. Pad to the rank bound. This deterministic injective encoding uses $O(\ell P)$ bits for an $\ell$ by $\ell$ matrix over $K$ of constant rank bound. For each matrix $M$ at a public point define
\[
            D:=M-M^{[1]}.
\]
We have $\rank D\le 2s+4$ by Eqs.~\eqref{eq:defect} and~\eqref{eq:public_line}, since the direction and its Frobenius image each have rank at most two. Fix a linear right inverse $\sigma$ of $z\mapsto z-z^q$ on its image over $\mathbb F_q$, using elimination. Record the encoding of $D$ and the $\ell^2$ entries of $M-\sigma(D)$ over $\mathbb F_q$, where $\sigma$ acts entrywise. This determines $M$. All $k$ encodings together use $O(k\ell P+k\ell^2u_0)=O(L)$ bits. The other public coordinates cost $(\ell+2c+3)P$ bits. Hence the first key is an injective function of the point alone even when distinct triples produce that point.

The common index for the two auxiliary tables consists of the encoding just given for each $W_j$, the rank encodings of all directions in Eq.~\eqref{eq:public_line}, and the affine coefficients of the extra coordinates. It depends only on the graph line. In the notation of Theorem~\ref{thm:polynomial_comparison}, append only its $(t,Z)$ to the second key and only its $(A,X,Y)$ to the third. Here the comparison time $t$ is distinct as a random variable from the outer time, which occurs as the argument in $A$. These keys use $O((k\ell+\nu H)P)=O(L)$ bits. Use fixed widths and disjoint tables, with arbitrary padding at unused indices. The total bit length is $2^{O(L)}$. Computing the keys and checking the replies take polynomial time by Lemma~\ref{lem:fields}, Theorem~\ref{thm:sat_equations} and the explicit operations of Theorem~\ref{thm:polynomial_comparison}.

Every triple used satisfies the required equation, so the honest tables still work on every tape. For any fixed proof the event tested is a function of the $k$ triples and independent randomness, with the same address maps in both laws. Apply Lemma~\ref{lem:efficient_sampler} one triple at a time. We have $h\ge64g$ and $k\le Q^{1/512}$ by Lemma~\ref{lem:fields}, so $kq^{-h+2\ell}=O(Q^{-1/2})$.
\end{proof}

\subsection{Reaching the grid by formal substitutions}

\begin{lemma}\label{lem:frobenius_cancellation}
Let $K=\mathbb F_Q$, $Q=q^h$, $g\ge 2\ell+1$, $h\ge64g$ and $s=8$. Write $[i]$ for the entrywise $q^i$ power, allowing negative iterates of the field automorphism on constants. For $U,V\in K^{\ell\times s}$ suppose the $\ell$ entries of the first column $u$ of $U$ are linearly independent over $\mathbb F_q$, and likewise for the first column $v$ of $V$. Define
\[
 T_d(X):=\sum_{i=0}^{d-1}X^{[i]},\qquad
 \Phi(C):=\sum_{d=1}^g T_d(U C_d (V^{[-d]})^\top),
                 \qquad C_d\in K^{s\times s}.
\]
If $W-W^{[1]}=L_* R_*^\top$ for $L_*=(U,T)$ and $R_*=(S,V)$ with $S,T\in K^{\ell\times s}$, then there is a tuple $C_*$ over $K$ such that $W+\Phi(C_*)=0$.
\end{lemma}
\begin{proof}
Write $U_i:=U^{[i]}$, $V_i:=V^{[i]}$, $u_i:=u^{[i]}$ and $v_i:=v^{[i]}$. Any $\ell$ consecutive $u_i$ form a basis of $K^\ell$. Indeed a nonzero dependence among $u_0,\ldots,u_{\ell-1}$ would give a nonzero polynomial $\sum_{i=0}^{\ell-1}a_i X^{q^i}$ vanishing on the entries of $u$. By $\mathbb F_q$-linearity it vanishes on their entire $q^\ell$-element span, contradicting its degree. Applying a field automorphism gives every other starting index. The same argument applies to $v_i$.

Use the matrix pairing $\langle H,X\rangle:=\sum_{a,b}H_{ab}X_{ab}$ and the field trace $\operatorname{Tr}$ from $K$ to $\mathbb F_q$. The pairing $\operatorname{Tr}\langle H,X\rangle$ is nondegenerate over $\mathbb F_q$ by nondegeneracy of the field trace pairing. The image of $\Phi$ is an $\mathbb F_q$-linear space. Suppose $H\in K^{\ell\times \ell}$ annihilates this image. Moving each Frobenius power from the pulse to $H$ under the trace gives, for each $d$,
\[
 0=\operatorname{Tr}\langle U^\top(\sum_{i=0}^{d-1} H^{[-i]})V_{-d},C_d\rangle
                  \qquad\text{for every }C_d .
\]
Thus the first matrix in this pairing is zero. Define $B_0:=0$ and $B_j-B_{j-1}:=H^{[j]}$ for all integers $j$. Applying $[j]$ to the zero matrix and taking $r=j-d$ gives
\begin{equation}\label{eq:moore_rectangle}
             U_j^\top B_j V_r=U_j^\top B_r V_r
                         \qquad(1\le j-r\le g).
\end{equation}

For each integer $p$ take $p\le j\le p+\ell$ and $p-\ell-1\le r\le p-1$. All pairs satisfy Eq.~\eqref{eq:moore_rectangle}. Concatenate the $U_j$ horizontally as $U'$ and the $V_r$ horizontally as $V'$. Stack the $U_j^\top B_j$ vertically as $A'$ and concatenate the $B_r V_r$ horizontally as $E'$. Then
\[
                    A'V'=(U')^\top E'.
\]
Both $U'$ and $V'$ have full row rank by the basis property. Multiplication by a right inverse of $V'$ gives $A'=(U')^\top B'_p$ for some matrix $B'_p$. Injectivity of $(U')^\top$ now gives $E'=B'_p V'$. Consecutive rectangles have $\ell$ common indices $r$ for which the columns of the $V_r$ span $K^\ell$. Hence all $B'_p$ equal one matrix $B_*$, and for every integer $j$ we have
\[
             U_j^\top(B_j-B_*)=0,\qquad (B_j-B_*)V_j=0 .
\]

Since $B_{j+h}-B_j=\operatorname{Tr} H$ entrywise and $U_{j+h}=U_j$, we get $U_j^\top\operatorname{Tr} H=0$ for all $j$. Spanning gives $\operatorname{Tr} H=0$, so $B_j$ is periodic with period $h$. Write $W_j:=W^{[j]}$. Summing by parts over this period gives
\[
\begin{aligned}
 \operatorname{Tr}\langle H,W\rangle
   &=\sum_{j=0}^{h-1}\langle B_j-B_{j-1},W_j\rangle\\
   &=\sum_{j=0}^{h-1}\langle B_j-B_*,W_j-W_{j+1}\rangle=0,
\end{aligned}
\]
where the last equality uses $W_j-W_{j+1}=U_j(S^{[j]})^\top+T^{[j]}V_j^\top$ and the two annihilation identities. Every matrix annihilating the image of $\Phi$ therefore annihilates $-W$. Taking the double orthogonal complement proves the claim.
\end{proof}

\begin{lemma}\label{lem:paths}
Under Lemma~\ref{lem:frobenius_cancellation}, let $Y_1,\ldots,Y_\ell$ be independent indeterminates. There is a tuple $C(Y)$ of polynomial matrices over $K$ and an additive polynomial map $w:K\to K^\ell$ such that
\begin{equation}\label{eq:moore_grid}
                 W+\Phi(C(Y))=(w(Y_1),\ldots,w(Y_\ell))
\end{equation}
as a formal matrix identity, with the displayed vectors as columns. The image of $w$ contains every vector of $\mathbb F_q^\ell$. In particular every grid matrix has a preimage, and any two grid matrices differing in one column can be joined by a polynomial path with all the other columns fixed. The entries of $C(Y)$ have degree at most $q^\ell$ and those of $w$ have degree at most $q^{\ell-1}$.
\end{lemma}
\begin{proof}
For a polynomial, $[i]$ with $i\ge0$ denotes its actual $q^i$th power, including the powers of its indeterminates. All negative indices below occur only on constants. With $u_i,v_i$ as in Lemma~\ref{lem:frobenius_cancellation}, choose a nonzero relation
\[
                      \sum_{p=0}^\ell a_p u_{-p}=0.
\]
The basis property proved there gives $a_0a_\ell\ne0$. Define
\[
                   G(X):=\sum_{p=0}^\ell(a_p X)^{[p]} .
\]
Fix a column index $j$. For the $j$th standard vector $e_j$ of $K^\ell$, choose coefficients $b_n$ such that
\[
               \sum_{n=\ell+1}^{2\ell} b_n v_{-n}=e_j,
\]
again by the basis property. Define $b_n:=0$ outside this range. Let $E_{11}$ be the $s$ by $s$ matrix unit at $(1,1)$. For $1\le d\le g$ define
\[
           c_d(X):=\sum_{p=0}^\ell(a_p b_{p+d}X)^{[p]},\qquad
           C_d^{(j)}(X):=c_d(X)E_{11}.
\]
Each pair $0\le p\le \ell$, $\ell+1\le n\le2\ell$ occurs with $d=n-p$ in the allowed range. Thus
\[
\begin{aligned}
 \sum_{d=1}^g c_d(X)v_{-d}
   &=\sum_{p=0}^\ell(a_p X\sum_{n=\ell+1}^{2\ell} b_n v_{-n})^{[p]}
     =G(X)e_j,\\
 \sum_{d=1}^g u_d c_d(X)^{[d]}
   &=\sum_{n=\ell+1}^{2\ell}
          (b_n X\sum_{p=0}^\ell a_p u_{-p})^{[n]}=0 .
\end{aligned}
\]
The first equality uses $v_{-n}^{[p]}=v_{-d}$ and the second calculation uses $u_{-p}^{[n]}=u_d$.

Define $P_j(X):=\Phi(C^{(j)}(X))$. Telescoping $T_d(Z)-T_d(Z)^{[1]}=Z-Z^{[d]}$ now gives
\[
         P_j(X)-P_j(X)^{[1]}=uG(X)e_j^\top,\qquad P_j(0)=0 .
\]
This equation has at most one polynomial solution with zero constant term, since a nonconstant polynomial cannot equal its $q$th power. Define
\[
  w(X):=\sum_{i=0}^{\ell-1} w_i X^{q^i},
       \qquad w_i:=\sum_{p=0}^i a_p^{[i]}u_{i-p}.
\]
We have $w_0=a_0u$, and for $1\le i<\ell$ we have $w_i-w_{i-1}^{[1]}=a_i^{[i]}u$. The defining relation of the $a_p$ raised to $[\ell]$ gives $-w_{\ell-1}^{[1]}=a_\ell^{[\ell]}u$. Therefore $w-w^{[1]}=u G$ and $P_j(X)=w(X)e_j^\top$.

The columns $w_0,\ldots,w_{\ell-1}$ form a basis since their expressions in the ordered basis $u_0,\ldots,u_{\ell-1}$ are triangular with diagonal entries $a_0^{[i]}\ne0$. Thus $X$ can be recovered from $w(X)$ by applying a fixed $K$-linear functional, even over an algebraic closure. The polynomial $G$ has degree $q^\ell$ and derivative $a_0\ne0$, so it has $q^\ell$ distinct roots over that closure. At each root $w(X)=w(X)^{[1]}$, so $w(X)\in\mathbb F_q^\ell$. These values are distinct by recoverability and hence give the entire grid. The same functional shows that every such root already belongs to $K$.

Finally take $C(Y):=C_*+\sum_{j=1}^\ell C^{(j)}(Y_j)$ with $C_*$ from Lemma~\ref{lem:frobenius_cancellation}. Additivity of all the powers proves Eq.~\eqref{eq:moore_grid}. For two grid matrices differing only at column $j$, keep the same preimages for all other columns and interpolate affinely between the two preimages for $Y_j$. This gives the claimed formal path. The degree bounds follow from the displayed formulas.
\end{proof}

\subsection{Soundness of the public checks}
\begin{lemma}\label{lem:public_check_soundness}
Suppose the input formula is unsatisfiable. Fix arbitrary values for the 24 public answers at every point and arbitrary univariate labels of degree at most $D_0$ for each of these answers on each line of Eq.~\eqref{eq:public_line}. The probability under ideal sampling of matching all labels at the sampled time and satisfying the seven public equations is at most $O(Q^{-1/200000})$.
\end{lemma}
\begin{proof}
Write the public point as $(t,x,M)$ with $M$ its matrix tuple and $x$ the $\ell+2c+2$ other coordinates. Append an independent uniform affine row of 24 elements $y$ to $x$ to form $\xi$. Write $A$ for the point answers. Define a scalar function of $t,\xi,M$ equal to $y\cdot A$ at valid points satisfying the public equations, and $t^{\lfloor Q^{1/2}\rfloor }$ elsewhere. The inner product of the given line labels with the varying row has degree at most $D_0+1\le q^{C_0}$. It matches this function whenever the public event occurs.

Apply Theorem~\ref{thm:extend_frobenius_sums} to this scalar function. It increases the degree allowance to at most $Q^{1/8}$ and costs $O(Q^{-1/200000})$ in probability. The final paths have common speeds. For each $j$ write $\Phi_j$ for the map of Lemma~\ref{lem:frobenius_cancellation} in matrix $j$. The paths are
\[
       W_j+\Phi_j(((t C_d)^{[p]})_{1\le d\le g}),\qquad p:=2g-2 .
\]
Split all parts as evenly as possible by Lemma~\ref{lem:separate}, starting from one part. Each split preserves the required law of independent speeds across the new parts. After $\lceil \log k\rceil$ rounds the speeds are independent for all matrices. When $k>1$, Lemma~\ref{lem:fields} gives $3^{\lceil \log k\rceil }\le q^3\le Q^{1/512}$. Thus the final degree is at most $Q^{1/7}$, within the degree allowance at every step, and the added error is $O((1+\log k)Q^{-1/100})$. By Lemma~\ref{lem:shift} insert independent uniform intercepts before the powers in each matrix. The joint law of the triples is unchanged conditional on the intercepts. Before fixing any triples, discard the exceptional cases of Lemma~\ref{lem:frobenius_cancellation} at cost $O(kq^{-h+2\ell})$ by Lemma~\ref{lem:uniform_triples} and the union bound.

Use variables $Z=(Z_{j,d})_{j,d}$ of the same sizes as the independent speeds. With the triples fixed the score is bounded by the best agreement of the scalar function, pulled back by
\[
                    M_j=W_j+\Phi_j(Z_j^{[p]}), \qquad Z_j=(Z_{j,d})_{1\le d\le g},
\]
with a polynomial $F(t,x,y,Z)$ of degree at most $Q^{1/7}$ on the full space, plus $O(Q^{-2/7})$. Indeed the path in $(t,x,y,Z)$ is a uniform graph line, so Lemma~\ref{lem:uniform_graph_lines} applies. The degree of the matrix substitution is at most $q^{p+g-1}\le Q^{3/64}$.

Matches on invalid points cost at most $Q^{-1/2}$ by the polynomial zero bound since the substitute has higher degree than $F$. At fixed valid $t,x,Z$, the identity $F=y\cdot A$ either holds formally in $y$ or matches with probability at most $Q^{-6/7}$. The 24 coefficients of the linear monomials in $y$ recover all answers at every formal identity point. Substitute them for the unknowns in the public equations, with the above $M$. Each residual has degree at most $Q^{1/4}$ for large $Q$. Indeed the proof of Theorem~\ref{thm:sat_equations} bounds the degree by $\max(4H,2H+M' D)$ for unknown degree $H\ge M_0-1$, matrix degree $D$ and $M':=(k\ell^2+\ell+c+1)(q-1)$, directly from Eq.~\eqref{eq:row}. Here $H=Q^{1/7}$ suffices. By Lemma~\ref{lem:fields}, $M'\le q^{C_0}\le Q^{1/64}$ eventually since $h\to\infty$.

Suppose all residuals vanish formally. In each matrix use fresh variables $Y_1,\ldots,Y_\ell$. Use $C(Y)$ of Lemma~\ref{lem:paths} and take its own component of $Z$ to be this polynomial tuple with the automorphism $[-p]$ applied only to its coefficients. Then this component raised to $[p]$ equals $C(Y^{[p]})$ as a formal identity. Thus the matrix columns become $w(Y_j^{[p]})$ for $1\le j\le \ell$. Each map covers $\mathbb F_q^\ell$ since $[p]$ permutes $K$. This gives a solution of the identities after replacing each column by a separate one-variable polynomial map. Theorem~\ref{thm:sat_equations} implies satisfiability, a contradiction. No degree bound is needed after this last substitution.

Consequently a nonzero residual exists. Every valid identity point belongs to its zero set, of mass at most $Q^{-3/4}$. Since $k=O(\log L)$ and $P\ge 2^{21}\sqrt L$, all losses sum to $O(Q^{-1/200000})$. Averaging over all triples proves the claim.
\end{proof}

\section{Simultaneous polynomial comparisons}\label{sec:comparison}
\subsection{One comparison for all coordinates}
\begin{theorem}\label{thm:polynomial_comparison}
Let $F$ be a finite field of order $q$ and let $K=F(\beta)$ have degree $k\ge1$ and order $Q=q^k$. Fix integers $h,a\ge1$ and $M,H\ge2$. Define
\[
 n:=\lceil \log M/\log H\rceil ,\qquad J:=n+1,\qquad
 e:=h(1+a+n(H-1)),\qquad b:=k-1+2J .
\]
Let $s=(s_1,\ldots,s_h)$ have any distribution on $K^h$, including distributions supported on a subfield. The first answer consists of $ha$ symbols $f_{ij}(s)\in K$ for $1\le i\le h$ and $1\le j\le a$. Each symbol can depend on the entire tuple. Fix any event $\mathcal E$ determined by $s$ and this answer.

There is a nonadaptive comparison using two additional answers of one and $2J$ symbols of $F$, respectively. Beyond the choice of $s$ it uses $2e+h(a+1)$ independent uniform elements of $K$ and one independent uniform element of $F$. All three addresses may carry a common index fixed before this experiment. The following assertions hold for every fixed value of that index.

If $f_{ij}(s)=p_{ij}(s_i)$ throughout the support, with each $p_{ij}\in K[S]$ of degree below $M$, the additional tables can make the comparison pass with certainty. For arbitrary tables we have
\begin{equation}\label{eq:joint_comparison}
\begin{aligned}
 \Pr[\mathcal E\text{ and comparison passes}]
 &\le \max_{(p_{ij})}\Pr_s[\mathcal E,\ f_{ij}(s)=p_{ij}(s_i)\text{ for all }i,j]\\
 &\quad +O(((k+1)b/q)^{1/3})+2b/Q ,
\end{aligned}
\end{equation}
where the maximum is over polynomials in $K[S]$ of degree at most $n(M-1)$ and the implicit constant is absolute.
\end{theorem}
\begin{proof}
Sample independent uniform $r\in K^h$, $u\in K^{h\times a}$, $X,Y\in K^e$ and $t\in F$, independently of $s$. Define $A:=(s,r,u)$ and
\[
             v(A):=\sum_{i=1}^h r_i^J\sum_{j=1}^a u_{ij}f_{ij}(s).
\]
For $0\le l<n$ and $1\le d<H$ define $\psi_{ld}(S):=S^{dH^l}$ if $dH^l<M$ and $\psi_{ld}(S):=0$ otherwise. Define $I(A)\in K^e$ by concatenating the $h$ blocks
\begin{equation}\label{eq:joint_digits}
               r_i,\qquad (r_i u_{ij})_j,\qquad
                         (r_i \psi_{ld}(s_i))_{l,d}.
\end{equation}
Write $V$ for the monic minimal polynomial of $\beta$ over $F$ and $[v]_F$ for the unique polynomial of degree below $k$ over $F$ taking value $v$ at $\beta$.

The point table gives $g(t,Z)\in F$ and the coefficient table at $(A,X,Y)$ gives the $2J$ coefficients of $C\in F[T]$ of degree below $2J$. For $t\ne\beta$ define
\[
          Z:=X+tY+I(A)/(t-\beta).
\]
The comparison requires
\begin{equation}\label{eq:joint_test}
             g(t,Z)=[v(A)]_F(t)+V(t)C(t).
\end{equation}
If $t=\beta$, which can occur only for $k=1$, define $Z:=X+tY$ and pass the comparison automatically, still requiring $\mathcal E$ in Eq.~\eqref{eq:joint_comparison}. All addresses are independent of the replies. The stated counts follow from the sampling and from the coefficient bound.

Lemma~\ref{lem:joint_trace} proves completeness. Define $\rho:=((k+1)b/q)^{1/3}$. For $\rho\ge1/2$ the bound is immediate. Otherwise Lemma~\ref{lem:joint_selection} gives a random choice of a polynomial $P$ over $K$ of total degree at most $b$ in $e$ variables, independent of $A$, such that
\[
 \Pr[\text{comparison passes and }v(A)\ne P(I(A))]=O(\rho).
\]
For each fixed choice of $P$, Lemma~\ref{lem:joint_coefficients} bounds the probability of $\mathcal E$ and equality by the maximum in Eq.~\eqref{eq:joint_comparison} plus $2b/Q$. Averaging over $P$ proves the claim.
\end{proof}

\subsection{Encoding and coefficient extraction}
\begin{lemma}\label{lem:joint_trace}
Under the completeness hypothesis of Theorem~\ref{thm:polynomial_comparison} there is a homogeneous polynomial $G$ of degree $J$ over $K$ satisfying $G(I(A))=v(A)$ for all relevant $A$. A single point table and a coefficient table fixed before $t$ satisfy Eq.~\eqref{eq:joint_test} for every such $A$, every $X,Y$ and every $t\ne\beta$ in $F$.
\end{lemma}
\begin{proof}
For $0\le x<M$ write $x=\sum_{l=0}^{n-1} d_l H^l$ in base $H$. For each nonzero digit use the entry $r_i \psi_{l d_l}(s_i)$ and for each zero digit use $r_i$. Every nonzero digit satisfies $d_l H^l\le x<M$. The product of the $n$ chosen entries and $r_i u_{ij}$ is $r_i^J u_{ij}s_i^x$. Taking the linear combination with coefficients from all $p_{ij}$ gives $G$.

Choose $B\in K[T]$ of degree below $k$ taking value one at $\beta$ and zero at each of its other conjugates. These conjugates are distinct since finite fields are perfect. For $k=1$ take $B=1$. Define
\[
\begin{aligned}
 g(t,z)&:=\operatorname{Tr}_{K/F}(B(t)G((t-\beta)z)),\\
 W(T)&:=B(T)G((T-\beta)(X+TY)+I(A)).
\end{aligned}
\]
Every argument of $G$ in $W$ has degree at most two, so $\deg W\le b$. Define $P_0(T):=\sum_\sigma \sigma W(T)$, with the automorphisms of $K/F$ acting on the coefficients alone. Then $P_0\in F[T]$ and $P_0(t)=g(t,Z)$ for $t\ne\beta$. At $\beta$ each nonidentity summand vanishes since $(\sigma B)(\beta)=\sigma(B(\sigma^{-1}\beta))=0$. Thus $P_0(\beta)=G(I(A))=v(A)$. The quotient
\[
                    C:=(P_0-[v(A)]_F)/V
\]
is in $F[T]$ of degree at most $b-k=2J-1$ and works for all required $t$.
\end{proof}

\begin{lemma}\label{lem:joint_coefficients}
For every fixed polynomial $P\in K[Z_1,\ldots,Z_e]$ of total degree at most $b$, there are polynomials $p_{ij}\in K[S]$ of degree at most $n(M-1)$ such that for each fixed $s$ with at least one $f_{ij}(s)\ne p_{ij}(s_i)$ we have
\[
                       \Pr_{r,u}[v(A)=P(I(A))]\le 2b/Q .
\]
\end{lemma}
\begin{proof}
Regard $P(I(A))$ as a formal polynomial in $s,r,u$. Extract the coefficient of $r_i^J u_{ij}$ in the variables $r,u$, prescribing zero powers for all other variables in these two arrays. By Eq.~\eqref{eq:joint_digits}, every contributing monomial uses exactly $J$ entries from block $i$ and none from any other block. Precisely one entry is $r_i u_{ij}$. Each of the remaining $n$ entries has degree at most $M-1$ in $s_i$ and involves no other $s$ coordinate. Hence the coefficient has the form $p_{ij}(s_i)$ with the asserted degree.

At fixed $s$ the corresponding coefficient of $v(A)$ is $f_{ij}(s)$. A single mismatch makes $v(A)-P(I(A))$ a nonzero polynomial in $r,u$. Its total degree is at most $\max\{J+1,2b\}=2b$. The polynomial zero bound gives the result for all mismatches together.
\end{proof}

\subsection{Translation and evaluation at the pole}
\begin{lemma}\label{lem:joint_residue}
Use a fixed basis of $K/F$ to identify $K^e$ with $F^{e_F}$, where $e_F:=ke$. There is a fixed $K$-linear map $w:K^e\to K^{e_F}$ such that the coordinates of $I(A)/(t-\beta)$ for $t\in F$ with $t\ne\beta$ are given by
\[
 D_A(t),\qquad D_A(T):=N_A(T)/V(T),\qquad
 N_A\in F[T]^{e_F},\quad\deg N_A<k .
\]
At $\beta$ the principal part of $D_A(T)$ is $w(I(A))/(T-\beta)$.
\end{lemma}
\begin{proof}
Let $u_1^*,\ldots,u_k^*$ be the trace-dual basis. It exists since the trace polynomial is nonzero of degree below $Q$ and multiplication by a nonzero element is bijective. For coordinate $c$ of $I(A)$ and basis position $j$ define
\[
       D_{A,cj}(T):=\sum_\sigma
                \frac{\sigma(u_j^* I_c(A))}{T-\sigma\beta},
\]
where the sum is over the automorphisms of $K/F$. At every allowed $t$ this is the trace giving the desired coordinate. Clearing $V$ yields an invariant numerator of degree below $k$. Only the identity summand has a possible pole at $\beta$. Its residue gives the claimed map $w(z)_{cj}:=u_j^*z_c$.
\end{proof}

\begin{lemma}\label{lem:joint_regular}
For every polynomial $R(T,Z')$ of total $Z'$-degree at most $b$ in $e_F$ variables with coefficients in $K(T)$ there is a polynomial $P_R$ over $K$ of degree at most $b$ in $e$ variables with the following property. Fix $A,Y$ and let $X$ be uniform in $F^{e_F}$. If $v(A)\ne P_R(I(A))$, then the probability that
\[
                    R(T,X+TY+D_A(T))
\]
is regular at $\beta$ with value $v(A)$ is at most $b/q$.
\end{lemma}
\begin{proof}
Use the map $w$ of Lemma~\ref{lem:joint_residue}. With $[U^j]$ denoting a Laurent coefficient, define
\[
               P_R(z):=[U^0]R(\beta+U,w(z)/U).
\]
A term $c_\alpha(T)(Z')^\alpha$ contributes $([U^{|\alpha|}]c_\alpha(\beta+U))w(z)^\alpha$. This proves the degree bound. Expand
\[
 R(\beta+U,X+(\beta+U)Y+D_A(\beta+U))-v(A)
                      =\sum_{j\ge-j_0} B_j(X)U^j .
\]
Each $B_j$ has degree at most $b$. If any $B_j$ with $j\le0$ is nonzero, the event requires it to vanish. The polynomial zero bound on $F^{e_F}$ applies also to coefficients in $K$, giving the claim.

Otherwise the series lies in $U K[X][[U]]$. By Lemma~\ref{lem:joint_residue} the substitution
\[
              X(U):=-(\beta+U)Y-D_A(\beta+U)+w(I(A))/U
\]
uses only regular power series. Each output coefficient uses finitely many terms, and the result is divisible by $U$. Its constant coefficient is $P_R(I(A))-v(A)$, contradicting the hypothesis.
\end{proof}

\subsection{A prediction independent of the tuple}
\begin{lemma}\label{lem:joint_selection}
Use the experiment of Theorem~\ref{thm:polynomial_comparison} and suppose $\rho:=((k+1)b/q)^{1/3}<1/2$. For every point table $g$ there is a choice $P=P(t,Z)$ of a polynomial over $K$ of total degree at most $b$ in $e$ variables, independent of $A$ as a random variable, such that for every first answer and coefficient table
\[
       \Pr[\text{comparison passes and }v(A)\ne P(I(A))]=O(\rho).
\]
\end{lemma}
\begin{proof}
Use the coordinates of Lemma~\ref{lem:joint_residue}. Form the list of distinct rational functions
\[
             R(T,Z')=B_0(T,Z'-D_{A'}(T)),
        \qquad B_0\in F[T,Z'],\quad \deg B_0\le b
\]
over all possible $A'$, for which
$\Pr_{t,z}[t\ne\beta,\ R(t,z)=g(t,z)]\ge\rho$ under uniform $(t,z)\in F^{1+e_F}$. Clearing $V^b$ gives numerator degree at most $(k+1)b$, since each translated variable has numerator degree at most $k+1$ over $V$. Distinct entries agree at allowed times on mass at most $\rho^3$. For list size $l$ and mean number $\mu$ of matching entries, counting no matches at excluded times, the second moment gives
\[
          l\rho\le\mu,\qquad
          \mu^2\le\mu+l^2\rho^3\le\mu+\mu^2/2 .
\]
Consequently $l\le2/\rho$. At each covered point choose the first matching entry in a fixed ordering and set $P:=P_R$ from Lemma~\ref{lem:joint_regular}. Elsewhere set $P:=0$. Since $X$ is uniform, $(t,Z)$ is uniform independently of $A$, including at the exceptional time. Thus $P$ is independent of $A$ before any conditioning on acceptance.

For each fixed $A$, define a scalar function on $F^{1+e_F}$ equal to $g(t,x+D_A(t))$ if $t\ne\beta$ and the translated point is uncovered, and to $t^{b+1}$ otherwise. Its agreement with any polynomial of total degree at most $b$ is at most $\rho+(b+1)/q$. Indeed, uncovered matches of mass at least $\rho$ would force the corresponding translate onto the list, by invariance of uniform measure under translation for each allowed $t$. Matches with the substitute value satisfy a nonzero polynomial equation. The right side of Eq.~\eqref{eq:joint_test} is a polynomial of degree at most $b$ fixed for each $X,Y$ before $t$. Lemma~\ref{lem:uniform_graph_lines} applied to the graph lines $(t,X+tY)$ now bounds acceptance at uncovered allowed points by
\[
              \rho+(b+1)/q+O((b/q)^{1/3})=O(\rho).
\]
The exceptional time costs at most $1/q$.

Fix $A,X,Y$. For each list entry compare $R(T,X+TY+D_A(T))$ with $[v(A)]_F(T)+V(T)C(T)$. After clearing $V^b$ their difference has degree at most $(k+1)b$, since $X+TY+D_A(T)-D_{A'}(T)$ has numerator degree at most $k+1$ over $V$. Unless the identity holds formally, an allowed match costs at most $\rho^3$ over $t$. Taking the union over the list bounds acceptance without the selected identity by $2\rho^2$ on covered points.

A formal identity gives regularity at $\beta$ with value $v(A)$. For each $A,Y$, Lemma~\ref{lem:joint_regular} and the union bound over the fixed list show that such an identity with $v(A)\ne P_R(I(A))$ costs at most $2b/(q\rho)=O(\rho^2)$ over $X$. These bounds cover all failures of the asserted prediction.
\end{proof}
\subsection{Uniform graph lines}
\begin{lemma}\label{lem:uniform_graph_lines}
Let $r\ge1$, let $F$ be any finite field of size $q$ and let $g:F^{1+r}\to F$. Choose $A,Y\in F^r$ and $t\in F$ independently uniformly. For every family of univariate polynomials $p_{A,Y}$ of degree at most $b\ge1$ we have
\[
  \Pr[g(t,A+tY)=p_{A,Y}(t)]
      \le \max_{\deg P\le b}\Pr_z[g(z)=P(z)]+O((b/q)^{1/3}),
\]
where $z$ is uniform on $F^{1+r}$ and the maximum uses polynomials of total degree at most $b$.
\end{lemma}
\begin{proof}
For $b\ge q$ the assertion is immediate. The graph lines are precisely the affine lines with first direction coordinate nonzero. Uniform $A,Y$ sample these uniformly, and $t$ gives a uniform point on each. The omitted fraction of affine lines is $(q^r-1)/(q^{r+1}-1)\le1/q$ by counting directions. Extend the line answers arbitrarily to omitted lines, using affine reparametrization where necessary. Lemma~\ref{lem:line_point} bounds the resulting acceptance by the displayed maximum plus $O((b/q)^{1/3})$. The loss of at most $1/q$ is absorbed in this error.
\end{proof}
\subsection{Quadratic direction families}
\begin{lemma}\label{lem:moment_quadratic}
Let $K$ be a field of order $Q$ in any characteristic, $E$ a finite extension of $K$, $g:K^d\to E$ and $0\le b\le Q^{0.55}$ an integer. For $B\in K^d$ define
\[
  \Lambda_b(B):=\mathbb E_X\max_{P\in E[T],\ \deg P\le b}
          \Pr_t[P(t)=g(X+tB)],
\]
with $X\in K^d$ and $t\in K$ independent uniform. For any joint law of $B_0,B_1,B_2\in K^d$ and an independent uniform $z\in K$,
\begin{equation}\label{eq:moment_quadratic}
 \mathbb E\Lambda_b(B_0+zB_1+z^2B_2)
       \le \mathbb E\Lambda_{3b}(B_0+B_2)+O(Q^{-1/100}).
\end{equation}
The bound also holds with $g:K^{1+d}\to E$ and $g(t,X+tB)$ in place of $g(X+tB)$. The constant is absolute.
\end{lemma}
\begin{proof}
Fix the three vectors and an independent uniform $X_0\in K^d$. Apply Lemma~\ref{lem:moment_three} to
\[
          f(t,x,y):=g(X_0+tB_0+xB_1+yB_2).
\]
A polynomial of degree at most $3b$ in three variables restricts to degree at most $3b$ on each line $(t,c,e+t)$. Uniform independent $t,c,e$ give a uniform point, so the mean best agreement on these parallel lines dominates the best global agreement at that degree. The two line families in the comparison have the same image intercept $X_0+cB_1+eB_2$, uniform independently of the slope data after averaging in $X_0$. Their image directions are $B_0+zB_1+z^2B_2$ and $B_0+B_2$. Averaging gives Eq.~\eqref{eq:moment_quadratic}. For the graph version include $t$ as the first argument of $g$ in the definition of $f$.
\end{proof}

\begin{lemma}\label{lem:moment_three}
With $K,E,Q,b$ as in Lemma~\ref{lem:moment_quadratic}, define $v(z):=(1,z,z^2)$ and $x_{c,e,z}(T):=(0,c,e)+Tv(z)$. For any $f:K^3\to E$ and labels $J_{c,e,z}\in E[T]$ of degree at most $b$, independent uniform $c,e,z,t\in K$ satisfy
\[
 \Pr[f(x_{c,e,z}(t))=J_{c,e,z}(t)]
    \le \max_{\deg G\le 3b}\Pr_{x\in K^3}[f(x)=G(x)]
          +O(Q^{-1/100}).
\]
Here the maximum is over polynomials in three variables over $E$ and the point on the right is uniform.
\end{lemma}
\begin{proof}
For sufficiently large $Q$ define $D:=\lfloor Q^{0.92}\rfloor$ and $\eta:=Q^{-1/25}$. The remaining bounded range is covered by the absolute constant. In the incidence graph keep only the matches, with a single value $f(x)$ at each point. Delete vertices on either side of current degree below $\eta Q$ until none remain. This loses at most $2\eta$ in incidence mass since each side has $Q^3$ vertices and there are $Q^4$ original incidences. If no edges remain the result follows.

Give $X=(X_1,X_2,X_3)$ weight one in each coordinate and $Y$ weight $b_+:=\max(1,b)$. There is a nonzero polynomial over $E$ of weighted degree at most $D$ vanishing at every $(x,f(x))$. Indeed
\[
       \binom{\lfloor D/2\rfloor+3}{3}
          (\lfloor D/(2b_+)\rfloor+1)>Q^3
\]
for large $Q$, since the count is $\Omega(D^4/b_+)=\Omega(Q^{3.13})$. It vanishes formally on every retained labeled line, since substitution gives degree at most $D<\eta Q$. Choose $A$ of least weighted degree among nonzero polynomials vanishing formally on those lines.

Some retained point has a nonzero partial derivative of $A$ at $(x,f(x))$. Otherwise every partial vanishes formally on every retained line by the same root count. Minimality forces all partials to vanish identically, giving $A=H^{\operatorname{char} K}$ for a lower-degree polynomial $H$ over the perfect field $E$. This contradicts minimality. At any such smooth point $A_Y\ne0$. Indeed if $A_Y=0$, differentiation along three incident lines makes the gradient in $X$ orthogonal to three independent Vandermonde columns, a contradiction.

Extract the subgraph on the smooth points and all lines incident to them, keeping just the edges at those points. Each such point keeps all its edges and each extracted line loses at most $D$ edges by the root bound for its nonzero restriction of $A_Y$. Each connected component now satisfies Lemma~\ref{lem:moment_component}, since $\eta Q-D\ge Q^{19/20}$ for large $Q$. Delete the extracted vertices on both sides, again prune all vertices of degree below $\eta Q$, and repeat with a fresh least-degree polynomial on the remaining lines. Each round extracts a nonempty subgraph if pruning leaves any edges. Over all rounds pruning still costs at most $2\eta$, counting each vertex only once. Edges discarded at nonsmooth points of extracted lines cost at most $D/Q$, counting each extracted line once.

For the resulting components write $a_i,c_i$ for their point and line densities, respectively, normalized by $Q^3$. By Lemma~\ref{lem:moment_component} each $a_i$ is at most the maximum in the statement. Both sums of densities are at most one. For any point set and line set of densities $a,c$ the incidence mass between them is at most $ac+\sqrt{2ac/Q}$. Indeed average the centered point indicator on translates of $Kv(z)$. By character orthogonality this retains just the frequencies $\xi$ with $\xi\cdot v(z)=0$. A nonzero frequency survives at most two slopes, so Parseval bounds the mean square over all lines by $2a/Q$. Cauchy--Schwarz gives the claim. Summing over the components costs at most
\[
       \sum_i a_i c_i+\sqrt{2/Q}\sum_i\sqrt{a_i c_i}
           \le \max_i a_i+\sqrt{2/Q}.
\]
The discarded mass is at most $2\eta+D/Q=O(Q^{-1/25})$, proving the estimate.
\end{proof}

\begin{lemma}\label{lem:moment_component}
Use $v,D,b_+$ from the proof of Lemma~\ref{lem:moment_three}, with $Q$ sufficiently large. Consider a nonempty connected graph of points $p$ with values $f(p)$ and lines $x(T)=(0,c,e)+Tv(z)$ with one label $J(T)$ of degree at most $b$ per line. Each edge at $t$ requires $p=x(t)$ and $f(p)=J(t)$. Assume every vertex has degree at least $Q^{19/20}$. Suppose $A(X,Y)$ of weighted degree at most $D$, with $Y$ of weight $b_+$, vanishes formally on the labeled lines and $A_Y(p,f(p))\ne0$ at every point. Then a polynomial of degree at most $3b$ over $E$ gives every point value and every line label.
\end{lemma}
\begin{proof}
At each point define the unique formal branch
\[
 A(p+V,\mathcal F_p(V))=0,\qquad
 \mathcal F_p(V)=\sum_{d\ge0} F_{p,d}(V),\qquad F_{p,0}=f(p),
\]
with $F_{p,d}$ homogeneous of degree $d$. At positive order the multiplier of the unknown part is $A_Y(p,f(p))$, giving existence and uniqueness over $E$. On every incident direction $v$ this gives $\mathcal F_p(Sv)=J(t+S)$ by uniqueness.

Work over the algebraic closure of $E$. Let $\mathcal C_j$ consist of sums of $j$ scalar multiples of vectors $v(z)$ over that closure. Define $M_3:=3D$, $M_2:=4M_3$, $M_1:=4M_2$. We claim that at all points $F_{p,d}$ vanishes on $\mathcal C_j$ for $jb<d\le M_j$. For $j=1$ interpolate in $z$, since $2d\le 2M_1=96D<Q^{19/20}$ and the incident slopes are distinct.

Suppose the claim holds for $j<3$. For $d\le M_{j+1}$ expand
\[
            F_{p,d}(\textstyle\sum_{i=1}^{j+1} T_i v(z_i)).
\]
By Lemma~\ref{lem:moment_move}, for each $i$ its total degree in the other variables is at most $jb$. Indeed substitute arbitrary scalar multiples of a common variable for those other variables and use that the closure is infinite. Thus any nonzero monomial with exponents $\alpha_i$ satisfies $d-\alpha_i\le jb$ for all $i$. Summing gives $jd\le(j+1)jb$, proving the induction. Three directions at distinct slopes span the space, so $F_{p,d}=0$ for $3b<d\le 3D$.

At one point define $G(X):=\sum_{d\le3b}F_{p,d}(X-p)$. Then $A(X,G(X))$ has degree at most $3D$ by the weights and vanishes through order $3D$ there. Hence it is identically zero. Uniqueness along each incident line identifies its restriction with the line label, and thus gives all adjacent values. Connectivity propagates the same argument.
\end{proof}

\begin{lemma}\label{lem:moment_move}
Use the notation and hypotheses of Lemma~\ref{lem:moment_component}. Fix $j\in\{1,2\}$ and suppose $F_{p,d}$ vanishes on $\mathcal C_j$ at every point for $jb<d\le M_j$. Then for every $w\in\mathcal C_j$, every slope $z$ over the algebraic closure and $d\le M_{j+1}$,
\[
                   \deg_T F_{p,d}(Tw+Sv(z))\le jb .
\]
\end{lemma}
\begin{proof}
Fix one incident line of direction $v=v(z)$, and write $a(T):=A_Y(x(T),J(T))$. Initially take $w=v(z_1)+\sum_{i=2}^j c_i v(z_i)$ and define
\[
       w(Z):=v(z+Z(z_1-z))+Z\sum_{i=2}^j c_i v(z_i).
\]
This path has degree at most two in $Z$, lies in $\mathcal C_j$ and goes from $v$ to $w$. Solve formally in $Z$ over the rational function field in $T,U$,
\begin{equation}\label{eq:moment_path}
 A(x(T)+(T-U)(w(Z)-v),\ J(T)+\textstyle\sum_{l\ge1} R_l(T,U)Z^l)=0 .
\end{equation}
Each coefficient is obtained by division by $a(T)$, which is nonzero at every retained parameter. Recursion gives $R_l$ of $U$-degree at most $l$, since a displacement of positive order has $U$-degree at most one. At any retained $t$ with $p=x(t)$ uniqueness gives
\[
          R_l(t+S,t)=[Z^l]\mathcal F_p(S w(Z)),\qquad l\ge1.
\]
Indeed both solutions have the same increment and constant value. The right side has zero coefficients at orders $jb<d\le M_j$ in $S$ by the hypothesis.

We prove successively for $1\le l\le 2M_{j+1}$ that $R_l$ is a polynomial in $T,U$ of $T$-degree at most $jb$. Isolate $a(T)R_l$ at order $l$ in Eq.~\eqref{eq:moment_path}. The remaining terms are polynomials by induction. The first argument has degree at most one in $T$ and every earlier coefficient of the second has degree at most $jb$. The weights therefore give $T$-degree at most $jD$ for the numerator $aR_l$. Also $\deg a+jb\le D-b_++jb\le jD$.

For each retained $t$ let $P_t(T)$ be the Taylor truncation of $R_l(T,t)$ at $T=t$ through degree $jb$. The polynomial
\[
                    a(T)R_l(T,t)-a(T)P_t(T)
\]
has degree at most $jD\le M_j$ and vanishes to order at least $M_j+1$ at $t$ by the gap just proved. It is zero, so $R_l(T,t)=P_t(T)$ formally. Since $R_l$ has $U$-degree at most $l$ and $l<Q^{19/20}$, interpolation in $U$ proves the induction. This uses no lower bound on $b$ in terms of the characteristic.

Finally substitute $T=t+W$, $U=t-V$ in Eq.~\eqref{eq:moment_path}. The solution equals
\[
                  \mathcal F_p(W w(Z)+V(w(Z)-v))
\]
by uniqueness at $p$. Its degree-$d$ homogeneous part in $W,V$ has $Z$-degree at most $2d$. For $d\le M_{j+1}$ the induction thus bounds its $W$-degree by $jb$, including the contribution of $J(t+W)$. In this finite polynomial evaluate $Z=1$, then set $W=T+S$, $V=-S$. This proves the conclusion for the chosen $w$ and incident slope. Scaling $T$ allows any nonzero first multiplier in $w$, and polynomiality includes zero. Each coefficient in the desired identity has degree at most $2d$ in the incident slope. Interpolation over the distinct incident slopes gives the result for all slopes.
\end{proof}

\subsection{Agreement on lines of incident flags}\label{subsec:incident_flags}
\begin{lemma}\label{lem:flag_agreement}
Let $K$ have order $Q$ and let $E$ be a finite extension. Write $p=(x,y,z,u)$ with $x,y\in K^6$, $z,u\in K$. A point $(x,z)$ lies on the hyperplane with equation $Z=z+y\cdot(X-x)$. The pair consisting of this point and this hyperplane is called a flag. We allow an additional scalar coordinate $u$.

Choose $p$ uniformly. Independently choose $(a,c)$ uniformly from the pairs of nonzero orthogonal vectors of $K^6$ and $d$ uniformly from $K$. Define the line
\[
           \mathcal{L}=p+K(a,c,y\cdot a,d).
\]
Let $0\le b\le Q^{0.55}$ be an integer. For any $f:K^{14}\to E$ and one polynomial $J_{\mathcal{L}}$ of degree at most $b$ on each such line, we have
\begin{equation}\label{eq:flag_test}
    \Pr[f(p)=J_{\mathcal{L}}(p)]
       \le \max_{\deg G\le 3b}\Pr_p[f(p)=G(p)]+O(Q^{-1/1000}),
\end{equation}
where $G$ is a polynomial over $E$ in the fourteen coordinates. The constant is absolute.
\end{lemma}
\begin{proof}
It suffices to treat sufficiently large $Q$. Define $\delta:=Q^{-1/1000}$, and consider the bipartite incidence graph between points and lines. Define a list of all distinct degree at most $3b$ polynomials matching $f$ on a fraction at least $\tau:=\delta^4/10000$ of the points. If its size is $l$ and the expected number of matches at a point is $\mu$, the polynomial zero bound for distinct polynomials gives
\[
              l\tau\le\mu,\qquad
              \mu^2\le \mu+l^2(3b/Q)\le \mu+\mu^2/2 .
\]
The last inequality uses $3b/(Q\tau^2)=O(Q^{-0.442})$. Thus $l\le2/\tau$.

Call a point covered if it matches a polynomial in the list. If the incidence mass of matches at uncovered points exceeds $\delta$, apply Lemma~\ref{lem:flag_core} just to those incidences. Choose one surviving point $p$. Lemma~\ref{lem:flag_assembly} gives a polynomial of degree at most $3b$ agreeing at every point of its surviving component. Starting at $p$, twice choose a uniform incident line and then a uniform point on that line, each time in the original graph. The probability of following four surviving edges is at least $(\delta/8)^4$. Whenever all four edges survive, the endpoint is uncovered and matches this polynomial.

By Lemma~\ref{lem:flag_mixing} the unconditional endpoint law is within $O(1/Q)$ of uniform. The polynomial therefore matches on at least $(\delta/8)^4-O(1/Q)>\tau$ of all points, a contradiction. Hence uncovered matches cost at most $\delta$.

Assign each covered point to its first matching polynomial. For every line on which some list polynomial restricts identically to the label, assign the line to the first such polynomial. A matching incidence at a covered point fails to have a common assignment only if the point's polynomial agrees with the line label at the point without agreeing identically, or two list polynomials agree at the point. The first event costs at most $3bl/Q$ by conditioning on the line and the second at most $3bl^2/Q$ by the point root bound. If the assignment classes on the two sides have densities $s_i,t_i$, Lemma~\ref{lem:flag_mixing} bounds the mass with a common assignment by
\[
    \sum_i s_i t_i+O(Q^{-1/4})\sum_i\sqrt{s_i t_i}
       \le \max_{\deg G\le3b}\Pr_p[f(p)=G(p)]+O(Q^{-1/4})
\]
by Cauchy--Schwarz. Since $3b(l+l^2)/Q=O(Q^{-0.442})$, summing the losses proves Eq.~\eqref{eq:flag_test}.
\end{proof}

\subsection{A comparison with central translations}
\begin{lemma}\label{lem:central_translations}
Let $K,E,Q,b$ be as in Lemma~\ref{lem:flag_agreement}, $r\ge6$, and let $f:K\times K^r\times K^r\times K\to E$ be arbitrary. For independent uniform $x,y\in K^r$, $z,\lambda,t\in K$ and an independent uniform pair $(a,c)$ of nonzero orthogonal vectors in $K^r$, we have
\begin{equation}\label{eq:flag_transfer}
\begin{aligned}
 &\E_{x,y,z,a,c}\max_{\deg J\le b}
   \Pr_t[f(t,x+ta,y+tc,z+t y\cdot a)=J(t)]\\
 &\hspace{1em}\le
 \E_{x,y,z,\lambda}\max_{\deg J\le4b}
   \Pr_t[f(t,x,y,z+t\lambda)=J(t)]+O(Q^{-1/100000}).
\end{aligned}
\end{equation}
All maxima are over univariate polynomials over $E$. The constant is absolute.
\end{lemma}
\begin{proof}
First take $r=6$ and apply Lemma~\ref{lem:flag_agreement} to $(x,y,z,u)\mapsto f(u,x,y,z)$ with optimal labels. Conditional on $d\ne0$, parametrize by $t=u+sd$ at displacement $s$. The new slopes $a/d,c/d$ have the same law, and at $t=0$ the three intercepts are uniform independently of them. Indeed the shift along the original line is invertible for fixed $a,c,u,d$, using $c\cdot a=0$. Hence the left side of Eq.~\eqref{eq:flag_transfer} differs from the acceptance in Eq.~\eqref{eq:flag_test} by at most $1/Q$. Restrict a maximizing $G$ to the lines with $u=t$ and third coordinate $z+t\lambda$. Averaged over the intercepts and slopes these lines give uniform points. This proves the comparison with degree $3b$.

For general $r$ let $U,V$ be the first six columns of a uniformly random invertible matrix and its inverse transpose respectively, so $V^\top U=I_6$. Take independent uniform offsets $x_0,y_0,z_0$ in the larger space. Apply the six-dimensional comparison after the substitution
\[
 (x,y,z)\longmapsto
     (x_0+Ux,y_0+Vy,z_0+z+y_0\cdot Ux).
\]
It carries each direction on the left to the required direction since
$(y_0+Vy)\cdot Ua=y_0\cdot Ua+y\cdot a$. The new intercept is uniform independently of the slopes. The pair $(Ua,Vc)$ is uniform on nonzero orthogonal pairs by transitivity. Indeed any nonzero vector and nonzero linear functional killing it can be taken to a first basis vector and a second coordinate functional by completing a basis of the kernel and adding one more vector. Central directions are unchanged. Averaging proves the assertion.
\end{proof}
\subsection{Incidence mixing}
\begin{lemma}\label{lem:flag_mixing}
In the graph of Lemma~\ref{lem:flag_agreement}, the walk from any point to a uniform incident line and then a uniform point on the line, repeated twice, ends within total variation distance $O(1/Q)$ of uniform. For point and line sets of densities $s,t$, their incidence mass is at most $st+O(Q^{-1/4})\sqrt{st}$.
\end{lemma}
\begin{proof}
The affine translation
\[
 (x,y,z,u)\mapsto (x-x_0,y-y_0,z-z_0-y_0\cdot(x-x_0),u-u_0)
\]
preserves the graph and sends the initial point to zero. Ignore returns in either step, at cost at most $2/Q$. Then each step is a uniform move by $(a,c,y\cdot a,d)$ as in Lemma~\ref{lem:flag_agreement}, since nonzero rescaling preserves the law. Write $(a',c',d')$ for the second choice. The endpoint satisfies
\[
 X=a+a',\quad Y=c+c',\quad Z=c\cdot a',\quad U=d+d',\quad Y\cdot X-Z=c'\cdot a.
\]
Except with probability $O(1/Q)$, both $Z$ and $Y\cdot X-Z$ are nonzero. Indeed $a,a'$ are independent uniform nonzero vectors, proportional with probability $O(Q^{-5})$. Otherwise each cross pairing uses a nonzero functional on the corresponding perpendicular space.

For any endpoint with both quantities nonzero the intermediate point satisfies
\[
 Y\cdot a=Y\cdot X-Z,\qquad c\cdot X=Z,\qquad c\cdot a=0 .
\]
There are at most $Q^5$ choices of $a$, and $a$ cannot be proportional to $X$ since $a\ne0$ and $c\cdot X\ne0$. Thus there are at most $Q^4$ choices of $c$ and $Q$ of $d$. They determine the second move. Dividing $Q^{10}$ by the square of $(Q^6-1)(Q^5-1)Q$ gives at most $(1+O(1/Q))Q^{-14}$ per such endpoint. Summing the excess over uniform proves the first assertion.

Let $B$ average a line function over the lines through a point, with adjoint for uniform probability measures on both sides. The analyzed walk is $(BB^*)^2$. On functions of mean zero its supremum norm as an operator is $O(1/Q)$ by total variation. Applying this to eigenfunctions bounds every nonconstant singular value of $B$ by $O(Q^{-1/4})$. The centered indicators have norms at most $\sqrt{s},\sqrt{t}$, giving the second assertion.
\end{proof}

\subsection{Smooth points and polynomial restrictions}
\begin{lemma}\label{lem:flag_directions}
Let $K$ be a finite field of order $Q$ and $E$ a finite extension of $K$. Define
\[
 \mathcal V:=\{(a,c,d)\in K^6\times K^6\times K:
             a\ne0,\ c\ne0,\ a\cdot c=0\}.
\]
A polynomial over $E$ in $(a,c,d)$ of total degree at most $\Delta$ vanishing on more than $(2\Delta+1)Q^{11}$ elements of $\mathcal V$ belongs to the ideal generated by $a\cdot c$.
\end{lemma}
\begin{proof}
At most $Q^{11}$ triples have $a_6=0$, by choosing a nonzero $a$ in that hyperplane, then $c$ in $a^\perp$ and $d$ arbitrarily. On the remaining chart substitute $c_6=-\sum_{i=1}^5 a_i c_i/a_6$ and multiply by $a_6^\Delta$. The resulting polynomial in twelve variables has degree at most $2\Delta$ and more than $2\Delta Q^{11}$ zeros, so it vanishes identically by the polynomial root bound. The original polynomial is therefore divisible by $a\cdot c$ after inverting $a_6$. The polynomial $a\cdot c$ is primitive and linear in $c_6$, hence prime in the polynomial ring, and does not divide $a_6$. This gives the divisibility before localization.
\end{proof}

\begin{lemma}\label{lem:flag_core}
Let $K,E,Q,\mathcal V$ be as in Lemma~\ref{lem:flag_directions}, with $Q$ sufficiently large. Define $\delta:=Q^{-1/1000}$, $D:=\lfloor Q^{0.98}\rfloor$, and let $0\le b\le Q^{0.55}$ be an integer. For $p=(x,y,z,u)\in K^6\times K^6\times K\times K$ define
\[
 v_p(a,c,d):=(a,c,y\cdot a,d).
\]
Use the incidence graph between the points $p$ and the distinct lines $p+K v_p(a,c,d)$ for $(a,c,d)\in\mathcal V$. Give every point a value $f(p)\in E$ and every line $\mathcal{L}$ a polynomial label $J_{\mathcal{L}}$ over $E$ of degree at most $b$ in an affine parameter on $\mathcal{L}$. Suppose a set of incidences of relative size greater than $\delta$ satisfies $J_{\mathcal{L}}(p)=f(p)$.

There is a nonempty subgraph of these incidences with every point and line of relative degree at least $\delta/8$ in comparison with its original degree. There is a nonzero polynomial $A(P,W)$ over $E$ of weighted degree at most $D$, giving $z$ weight two, the other point coordinates weight one and $W$ weight $b_+:=\max(1,b)$. On every surviving line $\mathcal{L}$, $A(P,J_{\mathcal{L}}(P))$ vanishes formally for $P\in\mathcal{L}$. At every surviving point $p$ we have
\[
              A(p,f(p))=0,\qquad A_W(p,f(p))\ne0.
\]
\end{lemma}
\begin{proof}
Every point on a line has the same admissible direction for that line, since $(y+tc)\cdot a=y\cdot a$. Consequently each point has degree $|\mathcal V|/(Q-1)$ and each line has degree $Q$. The uniform incidence law is exactly the one obtained by choosing $p$ and $(a,c,d)$ independently and uniformly. Starting with the specified set, successively delete any point or line of relative degree below $\delta/4$. At most $\delta/4$ of the original incidence mass is charged to each side, leaving a nonempty graph.

A nonzero polynomial of weighted degree at most $D$ vanishes on all $(p,f(p))$. Use individual degrees at most $\lfloor D/30\rfloor$ in the fourteen point coordinates and at most $\lfloor D/(2b_+)\rfloor$ in $W$. The point coordinate weights sum to fifteen, so these monomials have weight at most $D$. Their number is at least
\[
               (D/30)^{14}D/(2b_+)=\Omega(Q^{14.15})>Q^{14}
\]
for large $Q$, giving a nonzero solution to the homogeneous vanishing constraints. This polynomial vanishes formally on every remaining labeled line by counting at least $\delta Q/4>D$ roots after substitution. Choose $A$ of least weighted degree among nonzero polynomials vanishing formally on all these labeled lines.

Suppose $A_W(p,f(p))=0$ at every remaining point. Differentiate the line identities at $p$. The linear form
\[
 \sum_{i=1}^6 a_i(\partial_{x_i}+y_i\partial_z)A
       +\sum_{i=1}^6 c_i\partial_{y_i}A+d\partial_u A,
\]
evaluated at $(p,f(p))$, vanishes on the directions of its remaining incidences. These account for at least $\delta|\mathcal V|/4$ triples, where $|\mathcal V|=(Q^6-1)(Q^5-1)Q$. Lemma~\ref{lem:flag_directions} implies that the linear form is zero. Thus
\[
 A_W,\quad (\partial_{x_i}+y_i\partial_z)A,\quad
 \partial_{y_i}A,\quad\partial_u A
\]
vanish at every remaining labeled point. Each has strictly smaller weighted degree than $A$, using weight two for $z$. By the same line root count and minimality, all are identically zero. Applying $\partial_{y_i}$ to $(\partial_{x_i}+y_i\partial_z)A=0$ and using $\partial_{y_i}A=0$ gives $\partial_z A=0$. Consequently every ordinary partial derivative vanishes identically. Over the perfect field $E$, $A$ is a power $B^{\operatorname{char} K}$. Since $A$ is nonconstant, $B$ has strictly smaller weight and vanishes formally on the same labeled lines, a contradiction.

Keep only points with $A_W(p,f(p))\ne0$ and lines incident to at least one such point. Every surviving point keeps all its incidences. Each surviving line loses at most $D$ points, by the root bound on its nonzero restriction of $A_W$. This gives both stated degree bounds and nonemptiness.
\end{proof}

\begin{lemma}\label{lem:flag_jet}
In the subgraph of Lemma~\ref{lem:flag_core}, define the algebraic set
\[
 N(p):=\{p+v_p(a,c,d): a\cdot c=0\}
\]
over an algebraic closure of $E$, allowing zero vectors. For every surviving $p$ there is a polynomial $G_p(P)$ over $E$ of ordinary total degree at most $b$ with $G_p(p)=f(p)$. Its restriction to each surviving incident line is its label. Moreover
\[
             A(P,G_p(P))=0\quad\text{formally on }N(p).
\]
The coefficients of $G_p(P)$ are evaluations of fixed rational functions of $(p,f(p))$ with common denominator nonvanishing there and numerator and denominator degrees at most $4b_+D$.
\end{lemma}
\begin{proof}
With $U$ denoting the fourteen point increments, expand
\[
 A(p+U,w+V)=\sum_{\alpha,j} A_{\alpha j}(p,w)U^\alpha V^j,
 \qquad h(p,w):=A_{0,1}(p,w).
\]
All coefficient polynomials have total degree at most $D$. For $w=f(p)$, the equation $A(p+U,w+V(U))=0$ has a unique formal solution with $V(0)=0$. Indeed at every positive homogeneous order $r$ the unknown part $V_r$ occurs as $h(p,w)V_r$, with $h(p,w)\ne0$. Solving in increasing order shows that every coefficient of $V_r$ has denominator $h^{2r-1}$ and numerator degree at most $(2r-1)D$. To see this, a contributing term other than $hV_r$ has $j$ factors of positive orders $r_1,\ldots,r_j$ with $\sum_i r_i=r-|\alpha|$. Their combined denominator has exponent $s:=2(r-|\alpha|)-j\le2r-2$, since $2|\alpha|+j\ge2$. Multiplying by $A_{\alpha j}$, dividing by $h$, and clearing the remaining $2r-2-s$ powers of $h$ gives the claimed bound by induction.

Define $G_p(P):=w+\sum_{r=1}^b V_r(P-p)$. For $b\ge1$ use common denominator $h^{2b-1}$, with translation adding at most $b$ to numerator degrees. For $b=0$ the sole coefficient is $w$. This proves the rational degree bound.

On each surviving line through $p$ the label solves the same formal equation in one parameter with the same initial value. Uniqueness and its degree bound imply that $G_p$ agrees identically with the label there. The polynomial
\[
   A(p+v_p(a,c,d),G_p(p+v_p(a,c,d)))
\]
has ordinary degree at most $D$ in $(a,c,d)$ by the weights defining $A$. It vanishes on at least $\delta|\mathcal V|/8>(2D+1)Q^{11}$ triples. Lemma~\ref{lem:flag_directions} implies the formal identity on $N(p)$.
\end{proof}
\subsection{Interpolation across intersecting restrictions}
\begin{lemma}\label{lem:flag_hyperplanes}
Let $\mathcal A\subset K^6$ satisfy $|\mathcal A|>10(e+1)^2 Q$ for an integer $e\ge0$. On each hyperplane $T=a\cdot Y$ for $a\in\mathcal A$, suppose a polynomial $P_a$ over $E$ of degree at most $e$ in $Y$ and auxiliary variables is specified. Suppose every pair agrees formally on the intersection of its two hyperplanes. There is one polynomial in $T,Y$ and the auxiliary variables of total degree at most $e$ with all the given restrictions.
\end{lemma}
\begin{proof}
Choose $2e+1$ members with no three collinear. Greedily exclude previous points and all lines through pairs of them, using fewer than $10(e+1)^2Q$ points at each stage. Start with the first restriction. When adding the next $a$, the difference on its hyperplane vanishes on every earlier intersection, so it is divisible by the product of the linear forms $(a-a')\cdot Y$ over earlier $a'$. They are pairwise nonproportional. Extend the quotient independently of $T$ and correct by multiplying it by the product of $T-a'\cdot Y$. This preserves the degree and all previous restrictions, and a product of degree greater than $e$ forces the difference to be zero.

For any other $a$, each line through $a$ contains at most two chosen points. There are at least $e+1$ distinct intersection hyperplanes in $T=a\cdot Y$. The same divisibility forces agreement there as well.
\end{proof}

\begin{lemma}\label{lem:flag_slice}
Use the setting of Lemma~\ref{lem:flag_core}, translated so that the origin is a surviving point. Fix $c\in K^6$ with $c_1c_2\ne0$. Suppose that for each of at least $\delta^2 Q^5/400$ distinct $a\in c^\perp$ there is a surviving point $v=(a,c,0,d)$ on a surviving line through zero, with both incidences present. On the hyperplane $z=c\cdot x$ there is a polynomial $G_c(x,y,u)$ of degree at most $3b$ equal to $f(0)$ at zero and satisfying
\[
             A(x,y,c\cdot x,u,G_c(x,y,u))=0
\]
identically.
\end{lemma}
\begin{proof}
For each such $a$ choose one witness $v$. By Lemma~\ref{lem:flag_jet}, its polynomial $G_v$ gives $f(0)$ at zero and solves the equation on $N(v)$. In the hyperplane $z=c\cdot x$, define $Y:=y-c$. The extra equation of $N(v)$ is
\[
                         (x-a)\cdot Y=0 .
\]
For $i=1,2$ introduce $T$ and write $x_{\ne i}$ for the five retained coordinates. In $G_v(x,Y+c,c\cdot x,u)$ substitute
\[
                   x_i=\frac{T-\sum_{j\ne i} x_j Y_j}{Y_i}
\]
and multiply by $Y_i^b$. This gives a polynomial of degree at most $2b$ in $T,Y,x_{\ne i},u$, since replacing a factor $x_i$ costs at most one extra degree after clearing its denominator. Restrict it to $T=a\cdot Y$.

For two such restrictions, on their intersection invert $Y_i$. After undoing the factor $Y_i^b$, both values solve the same equation in the last indeterminate of $A$. The coordinate ring here is an integral domain, obtained from a polynomial ring by imposing $(a-a')\cdot Y=0$ and inverting $Y_i$. At $Y=-c,T=0,x_{\ne i}=0,u=0$ both solutions take the value $f(0)$. The divided difference of $A$ evaluated at these solutions takes the value $A_W(0,f(0))\ne0$ there. Its product with their difference vanishes identically, so the solutions agree. The scaled restrictions therefore agree even before localization, by injectivity.

Apply Lemma~\ref{lem:flag_hyperplanes} with $e=2b$ for each $i$. Its size hypothesis holds since $10(2b+1)^2Q=O(Q^{2.1})$ and $\delta^2Q^5/400=Q^{4.998}/400$. Substitute $T=x\cdot Y$ in the two resulting polynomials to obtain $M_1,M_2$ of degree at most $4b$. Modulo each $(x-a)\cdot Y$ we have
\[
             M_i=Y_i^b G_v(x,Y+c,c\cdot x,u).
\]
Indeed this follows on inverting $Y_i$ and then in the full quotient, since $(x-a)\cdot Y$ is irreducible by primitivity and linearity in $x_i$. These irreducible polynomials are nonassociate for distinct $a$. Their product divides $M_1Y_2^b-M_2Y_1^b$ and has degree greater than $5b$. Thus the latter difference is zero. Coprimality gives $M_i=Y_i^b G_c(x,Y+c,u)$ for a common polynomial $G_c$ of degree at most $3b$. It agrees with $G_v$ modulo every indicated quadratic, and in particular has the correct value at zero. Finally the claimed identity has degree at most $3D$ by the weights on $A$. Its left side is divisible by all the same quadratics, forcing it to vanish.
\end{proof}
\begin{lemma}\label{lem:flag_assembly}
Under Lemma~\ref{lem:flag_core}, every connected component of the surviving graph admits one polynomial over $E$ of degree at most $3b$ agreeing with all of its point and line labels.
\end{lemma}
\begin{proof}
Translate one point to zero as in Lemma~\ref{lem:flag_mixing}. The affine change and its inverse preserve both the ordinary degree bound and the weighted degree bound, since the third coordinate has weight two. At least
\[
   \frac{\delta}{8}\frac{(Q^6-1)(Q^5-1)Q}{Q-1}
               (\delta Q/8-1)
           \ \ge\ \frac{\delta^2}{100}Q^{12}
\]
distinct nonzero neighbors of zero have both incidences present. To use Lemma~\ref{lem:flag_slice}, delete the neighbors with $c_1c_2=0$, at most $2Q^{11}$. Each pair $(a,c)$ occurs with at most $Q$ choices of $d$, so at least $\delta^2 Q^{11}/200$ distinct pairs remain. Discarding $c$ having fewer than $\delta^2 Q^5/400$ witnesses leaves at least $\delta^2 Q^6/400$ choices of $c$, since $a\in c^\perp$.

Apply Lemma~\ref{lem:flag_slice} to each remaining $c$. For any two such hyperplanes the intersection contains zero and is a linear space. The two polynomials there agree by the divided difference argument of that lemma, since both solve $A=0$ and take the same simple root at zero. Apply Lemma~\ref{lem:flag_hyperplanes} with $T=z$, $Y=x$ and $e=3b$. There are at least $Q^{5.998}/400$ choices, exceeding both $10(3b+1)^2Q$ and $3D$ for large $Q$. This gives a polynomial $G$ of degree at most $3b$. Then $A(P,G(P))$ is divisible by every $z-c\cdot x$, hence zero by its degree bound $3D$.

At each incident surviving line through zero, the restriction of $G$ and the label solve this same formal equation and agree at a simple root. The divided difference again forces equality on the whole line. Each adjacent surviving point therefore has the right value and is itself simple. Induction along paths proves the assertion, and undoing the translation preserves the degree.
\end{proof}

\section{Extending Frobenius sums}\label{sec:frobenius_sums}
\subsection{The comparison}
\begin{theorem}\label{thm:extend_frobenius_sums}
Use the parameters of Lemma~\ref{lem:fields}, in particular $h\ge64g$. Take $k$ independent uniform triples of Lemma~\ref{lem:uniform_triples}. Write $W,L_*,R_*$ for the resulting tuple of triples. Operations on these matrices and their columns, including products, sums and powers, are taken componentwise in the $k$ copies. All other data, including every speed matrix, frame, scalar, and time, are shared by the copies unless specified otherwise. The bounds are uniform in $k$ and in the number of affine coordinates. All degree cutoffs in this section are positive integers. Let $t$ be uniform in $K$ and $\xi(t)$ a vector of any finite number of independent uniform affine functions of $t$, with all choices independent of the tuple of triples. For a scalar function $f$ and random matrix path $M(t)$ write
\[
 \mathcal S_b(M):=\E_{\rm path}\max_{\deg J\le b}
              \Pr_t[f(t,\xi(t),M(t))=J(t)].
\]
Here the expectation includes the affine functions and excludes $t$. Let $U_a$ consist of the first $a$ columns of $L_*$ and $V_c$ of the last $c$ columns of $R_*$. For $a+c\le2s$ and nonnegative integers $p_d$ use the path
\begin{equation}\label{eq:family}
   W+\sum_{d=1}^r T_d(U_a (t C_d)^{[p_d]} (V_c^{[-d]})^\top)
\end{equation}
with $C_d$ independent uniform $a$ by $c$ matrices. Here $T_d(X):=\sum_{i=0}^{d-1}X^{[i]}$. Denote its score by $S_b(r,a,c;p_\bullet)$, using $p$ in the last argument when all $p_d=p$.

For $1\le b\le q^{C_0}$ and sufficiently large $N$ there is $b'\le Q^{1/8}$ such that
\[
     S_b(1,2,2;0)
       \le S_{b'}(g,s,s;2g-2)+O(Q^{-1/200000}).
\]
\end{theorem}
\begin{proof}
To see the role of sharing, fix any auxiliary parameters used in a change of variables on a single triple. Each bijection of Lemmas~\ref{lem:shift} and~\ref{lem:bijection} acts in parallel on all copies and therefore preserves the product law even conditionally on those parameters. A single set of coefficient variables controls the entire tuple in each application of Lemmas~\ref{lem:uniform_graph_lines}, \ref{lem:moment_quadratic} and~\ref{lem:central_translations}. The scalar function can depend jointly on all copies. No independence between its values on different paths is assumed.

At a stage of length $r$ suppose the two widths are two and $p=2r-2$. Lemma~\ref{lem:length_doubling} doubles the length while reducing both widths to one at a degree cost of $4q^r$. Lemma~\ref{lem:restore} restores the widths and advances the common exponent to $p+2r=4r-2$, at cost at most $9 q^{4r}$. This is the hypothesis of the next stage. Begin at $r=1$ and double up to $g$. In the last stage directly restore to widths $s=8$ instead of two, with an additional multiplier of at most $3^4$.
As $g$ is a power of two and $h\ge64g$, the logarithm of the largest degree used is bounded by
\[
      (C_0+5(g-1))\log q+O(\log g)\le (\log Q)/8 .
\]
Here $C_0=10$ and $g\to\infty$ by Lemma~\ref{lem:fields}. This verifies the $Q^{0.55}$ hypotheses of the comparison lemmas throughout. The cost in probability is $O((1+\log g)Q^{-1/100000})=O(Q^{-1/200000})$. The initial and final common powers are $0$ and $2g-2$ as claimed.
\end{proof}

\begin{lemma}\label{lem:shift}
In Eq.~\eqref{eq:family} replace $U_a,V_c$ by $U=L_*\alpha$, $V=R_*\beta$, where $\alpha,\beta$ each have linearly independent columns, of widths $a,c$ in $K^{2s}$, with $\alpha^\top\beta=0$. These frames can be fixed or drawn jointly independently of the triples, speeds, affine functions and time. The score is unchanged. For any fixed matrices $D_d$ the change
\begin{equation}\label{eq:shift}
\begin{aligned}
 W&\longmapsto W+\sum_d T_d(U D_d(V^{[-d]})^\top),\\
 L_*&\longmapsto L_*-\sum_d U^{[d]}D_d^{[d]}\beta^\top,\\
 R_*&\longmapsto R_*+\sum_d V^{[-d]}D_d^\top\alpha^\top
\end{aligned}
\end{equation}
preserves the law of the tuple of triples and both images $U,V$.
\end{lemma}
\begin{proof}
For each invertible $G$ of size $2s$ take
\[
  (\alpha,\beta,L_*,R_*)\longmapsto
      (G\alpha,G^{-\top}\beta,L_*G^{-1},R_*G^\top).
\]
This preserves $L_* R_*^\top,U,V$ and is a bijection on the possible triples for fixed $G$. It acts transitively on the frame pairs. Indeed complete the first family to a basis of the kernel of $\beta^\top$, then add columns dual to the given covectors. This proves the score assertion. For Eq.~\eqref{eq:shift}, the product of the two increments in the factors vanishes by $\beta^\top\alpha=0$. The linear changes in the product agree with the change in $W-W^{[1]}$ by
\[
                T_d(X)-T_d(X)^{[1]}=X-X^{[d]} .
\]
Also $U,V$ are unchanged by the same orthogonality. The translations compose by adding the $D_d$, so they are bijective.
\end{proof}

\begin{lemma}\label{lem:polynomial_substitution}
In the path of Theorem~\ref{thm:extend_frobenius_sums} replace the $t C_d$ before the powers by arbitrary polynomial matrices $P_d(t)$ of degree at most $D\ge1$. Their coefficients may have any joint law independent of the tuple of triples, the affine functions and the time. With the same widths and powers we have
\[
      S_b^{\rm old}\le S_{Db}^{\rm new}+O((b/Q)^{1/3}).
\]
In particular one may increase each $p_d$ by an arbitrary integer in $\{0,\ldots,e\}$ at cost $D=q^e$.
\end{lemma}
\begin{proof}
Insert independent uniform intercepts $X_d$ before the powers. This preserves the law by Lemma~\ref{lem:shift} with $D_d=X_d^{[p_d]}$. For fixed triple and frames apply Lemma~\ref{lem:uniform_graph_lines} to the function in $t,\xi$ and the pre-power coefficient coordinates. The original score is bounded by the best global polynomial agreement at degree $b$ plus the indicated error. Along $X_d+P_d(t)$ and the affine functions the global polynomial has degree at most $Db$. At every $t$, uniform independent intercepts give the uniform law in the other coordinates. Thus the new score with intercepts dominates this global agreement. Average over triples and remove intercepts by the same invariance. In particular one may use $P_d(t)=(t C_d)^{[e_d]}$ for $0\le e_d\le e$.
\end{proof}

\subsection{Restoring the column spaces}
\begin{lemma}\label{lem:width}
Assume first that $p_d$ is constant over the lengths in Eq.~\eqref{eq:family}. Doubling $a$ subject to $2a+c\le2s$ gives
\[
        S_b^{\rm old}\le S_{3b}^{\rm new}+O(Q^{-1/100})
                    \qquad(1\le b\le Q^{0.55}).
\]
If $p_d+d$ is constant instead, the same estimate holds for doubling $c$ subject to $a+2c\le2s$.
\end{lemma}
\begin{proof}
Use a fixed frame $\alpha_*$ of the enlarged width $2a$ annihilated by $\beta^\top$. For the old left frame use $\alpha_*(A_0+z A_1)$, with $A_0,A_1$ independent uniform $2a$ by $a$ matrices and $z$ independent uniform in $K$. At each fixed $z$ this is a frame except with probability $O(1/Q)$ by successive column exposure. Use speeds $C_{d,0}+z^{[-p_d]}C_{d,1}$ with fresh independent uniform matrices of the old sizes. At each fixed $z$ they are independent uniform. Thus the old score changes by at most $O(1/Q)$ by Lemma~\ref{lem:shift}.

Work with the enlarged frames and insert uniform intercepts before the powers by Lemma~\ref{lem:shift}. In these coordinates the slope at length $d$ is
\[
 (A_0^{[-p_d]}+z^{[-p_d]} A_1^{[-p_d]})
                   (C_{d,0}+z^{[-p_d]}C_{d,1}).
\]
The whole slope is quadratic in a single independent uniform scalar $z^{[-p_d]}$ since $p_d$ is constant. The evaluated function in the enlarged coordinates is independent of this scalar. Include the unchanged affine speeds of $\xi$ and use the graph version of Lemma~\ref{lem:moment_quadratic}. It adds the constant and quadratic coefficients, which is concatenation of $A_0,A_1$ acting on the stacked speeds. The concatenated square matrix is invertible except with probability $O(1/Q)$, and then the slopes are independent uniform given that matrix. Remove the intercepts to obtain the assertion.

For the right side use $\beta_*(B_0+zB_1)$ with $\beta_*$ of width $2c$ annihilated by $\alpha^\top$. The matrix multiplying the speed on the right before the power is now
\[
     (B_0^{[-d-p_d]}+z^{[-d-p_d]}B_1^{[-d-p_d]})^\top
\]
because the right frame already carries the power $[-d]$. Use speeds $C_{d,0}+z^{[-d-p_d]} C_{d,1}$. The scalar is common to all lengths by the second hypothesis, so exactly the same graph comparison and invertibility calculation apply. Negative iterates here act only on sampled field elements.
\end{proof}

\begin{lemma}\label{lem:restore}
Suppose the lengths are $1,\ldots,2r$ with common power $p$, and both widths are one. For $w=2$ or $w=8$ one has
\[
 S_b(2r,1,1;p)
   \le S_{3^{2\log w}q^{4r}b}(2r,w,w;p+2r)+O(Q^{-1/100}),
\]
provided the final degree on the right is at most $Q^{0.55}$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:width} $\log w$ times to the left side. Increase $p_d$ from $p$ to $p+2r-d$ by Lemma~\ref{lem:polynomial_substitution} at degree cost at most $q^{2r}$. Now $p_d+d$ is constant, so apply Lemma~\ref{lem:width} $\log w$ times on the right side. Increase $p_d$ by $d$ to reach the common power $p+2r$, at cost at most $q^{2r}$. All widths sum to at most $2s$, and the finitely many errors of Lemma~\ref{lem:polynomial_substitution} are $O(Q^{-0.15})$ each.
\end{proof}

\subsection{Doubling the range of lengths}
\begin{lemma}\label{lem:probes}
Fix $r\ge1$, $p\ge0$ and retain one column $\alpha=e_1$ and one column $\beta=e_{2s}$ in the two frames, writing $u:=L_*\alpha$ and $v:=R_*\beta$. Let $d_*=2s-2$ and $J_*$ be the inclusion of the middle $d_*$ coordinates. Define $J_1,J_2$ from $J_*$ by adding independent uniform maps into $K\beta,K\alpha$, respectively. Then
\[
    J_2^\top J_1=I_{d_*},\qquad J_1^\top\alpha=J_2^\top\beta=0 .
\]
Choose a uniform orthogonal pair of nonzero columns $a,c$ of length $d_*$ independently of these maps. Choose independent uniform $b_1,\ldots,b_r\in K$ and define $v_i:=b_i v$. In addition to the independent speeds of $S_{bq^r}(r,1,1;p)$, add the following two terms to the matrix path.
\begin{equation}\label{eq:probes}
    T_r(t^{[p]}u ((R_*J_1 a)^{[-r]})^\top)
       +\sum_{i=1}^r T_i(t^{[p+r]}(L_*J_2 c)(v_i^{[-i]})^\top).
\end{equation}
The resulting score at degree $bq^r$ is at least $S_b(r,2,2;p)-O((b/Q)^{1/3})$.
\end{lemma}
\begin{proof}
In the two frames of width two fix the retained columns and choose the other columns uniformly among simultaneous extensions preserving independence on each side and orthogonality across sides. This gives the original score by Lemma~\ref{lem:shift}. The extra right column lies in $\alpha^\perp$ outside $K\beta$, and the extra left column lies in $\beta^\perp$ outside $K\alpha$. Their middle parts are thus a uniform orthogonal nonzero pair. The two components on the retained sides are independent uniform since each such pair admits all choices of the two components. The pair $J_1 a,J_2 c$ gives exactly this law, by conditioning on $a,c$ and using the independent uniform maps.

Use Lemma~\ref{lem:polynomial_substitution} in these frames with $D=q^r$. Retain the first entry at each length. In the entry for $u$ and the extra right column use $t$ only at length $r$. In the entry for the extra left column and $v$ at length $i$ use $t^{[r]} b_i^{[-i-p]}$. All other entries are zero. These prescriptions are disjoint even at $i=r$. Applying the $[p]$ powers gives Eq.~\eqref{eq:probes}.
\end{proof}

\begin{lemma}\label{lem:bijection}
Use the frames, maps and vectors of Lemma~\ref{lem:probes}. Define $H:=\sum_{i=1}^r v_i^{[-i]}$. For $x,y\in K^{d_*}$ and $z\in K$ define
\[
       D:=R_* J_1 x+zH,\qquad E:=L_* J_2 y+(z-y^\top x)u^{[r]} .
\]
For every fixed choice of this auxiliary data, the following is a bijection of the tuple of triples in Lemma~\ref{lem:uniform_triples} preserving $u,v$.
\begin{equation}\label{eq:change}
\begin{aligned}
 \widehat R_*&:=R_*+H y^\top J_2^\top+D^{[-r]}\alpha^\top,\\
 \widehat L_*&:=L_*-u^{[r]} x^\top J_1^\top-\sum_{i=1}^r b_i E^{[i]}\beta^\top,\\
 \widehat{W}&:=W+T_r(u(D^{[-r]})^\top)+\sum_{i=1}^r T_i(E(v_i^{[-i]})^\top).
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
The three relations $J_1^\top\alpha=0$, $J_2^\top\beta=0$ and $\alpha^\top\beta=0$ give $\widehat L_*\alpha=u,\widehat R_*\beta=v$. The telescoping change to $W-W^{[1]}$ is
\[
    u(D^{[-r]})^\top-u^{[r]}D^\top+EH^\top
                    -\sum_{i=1}^r E^{[i]}v_i^\top .
\]
The middle two terms sum to
\[
    -u^{[r]}x^\top J_1^\top R_*^\top+L_*J_2 y H^\top
                      -u^{[r]}(x^\top y)H^\top .
\]
These are the two linear terms and the cross term from the first changes to $L_*,R_*$ since $J_1^\top J_2=I_{d_*}$. The remaining linear terms are the two outer terms of the telescoping change, and all other cross terms vanish. Hence the change is $\widehat L_*(\widehat R_*)^\top-L_* R_*^\top$.

To recover the input use $u,v$ to obtain $H$. Recover $R_*J_1=\widehat R_*J_1-H y^\top$ and $L_*J_2=\widehat L_*J_2+u^{[r]}x^\top$, then $D,E$ and finally all original matrix triples. This is injective on a finite set and hence bijective.
\end{proof}

\begin{lemma}\label{lem:length_doubling}
If $1\le r\le g/2$, $p\ge0$ and $1\le 4bq^r\le Q^{0.55}$, then
\[
            S_b(r,2,2;p)
               \le S_{4bq^r}(2r,1,1;p)+O(Q^{-1/100000}).
\]
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:probes}. Average over independent uniform $x,y,z$ in Eq.~\eqref{eq:change}. Fix the original triple, the maps $J_1,J_2$, the $b_i$, the retained speeds and the affine functions of $t$. Form a function of $t,\widehat x,\widehat y,\widehat z$ by evaluating $f$ with the retained path at the changed triple, using
\[
             (x,y,z)=(\widehat x,\widehat y,\widehat z)^{[p+r]}.
\]
The function is independent of $a,c$. Apply Lemma~\ref{lem:central_translations} with pair $a^{[-p-r]},c^{[-p-r]}$, which has the required law. The horizontal change in the unhatted coordinates is
\[
     (x,y,z)\longmapsto
       (x+t^{[p+r]}a,\ y+t^{[p+r]}c,\ z+t^{[p+r]}y^\top a).
\]
It adds $t^{[p+r]}\widehat R_*J_1 a$ to $D$ and $t^{[p+r]}\widehat L_*J_2 c$ to $E$. The first assertion follows from $\widehat R_*J_1=R_*J_1+Hy^\top$. For the second use $c^\top a=0$ to cancel the quadratic term, and $\widehat L_*J_2=L_*J_2-u^{[r]}x^\top$. Thus the change in $\widehat{W}$ gives exactly Eq.~\eqref{eq:probes} at the changed triple. The retained terms are unchanged because $u,v$ are preserved for every $x,y,z$. By Lemma~\ref{lem:bijection} the changed triple is uniform conditionally on all auxiliary choices. This identifies the average score on the first side of Lemma~\ref{lem:central_translations} with the score of Lemma~\ref{lem:probes}.

On the second side the change adds $(t\lambda)^{[p+r]}$ to $z$ for independent uniform $\lambda$. The resulting change in $\widehat{W}$ is
\[
       \sum_{i=1}^r T_{r+i}((t\lambda)^{[p]}u(v_i^{[-r-i]})^\top).
\]
Indeed the change in $D^{[-r]}$ is $(t\lambda)^{[p]}H^{[-r]}$, giving the first $r$ powers in each sum. The change in $E$ is $(t\lambda)^{[p+r]}u^{[r]}$, giving the remaining $i$ powers. After reverting to a uniform triple by Lemma~\ref{lem:bijection}, conditional on $\lambda\ne0$ the new pre-power speeds are $\lambda b_i^{[-r-i-p]}$. These are independent uniform and independent of all retained speeds. Thus the second side has the required score at degree $4bq^r$, up to $1/Q$ from $\lambda=0$. The probability losses of the two lemmas give the claim.
\end{proof}

\subsection{Separating the matrix directions}
\begin{lemma}\label{lem:separate}
In the final paths of Theorem~\ref{thm:extend_frobenius_sums} write $p:=2g-2$. For a partition $\mathcal P$ of the $k$ matrices use independent uniform speeds at each length for each part, shared by all matrices of that part. Write $S_b(\mathcal P)$ for the resulting score with the same point function. Let $\mathcal P'$ split each part in at most two. For $1\le b\le Q^{0.55}$ we have
\[
               S_b(\mathcal P)\le S_{3b}(\mathcal P')+O(Q^{-1/100}).
\]
The constant is absolute.
\end{lemma}
\begin{proof}
Write $\Phi_j$ for the map of Lemma~\ref{lem:frobenius_cancellation} on matrix $j$, with the full widths $s,s$. Let $i(j)$ be its part in $\mathcal P$, and $\nu(j)\in\{0,1\}$ the child within that part, using only zero in case of no split. Take a uniform $z\in K$. For every original part $i$ take two vectors $C_{i,0},C_{i,1}$ of speed matrices over all lengths, independently uniform across parts and children, independently of $z$. For matrix $j$ use the speed vector
\[
                B_j(z):=z^{\nu(j)}(C_{i(j),0}+zC_{i(j),1}) .
\]
At fixed $z\ne0$ these speeds give the original score after averaging over triples. Indeed $C_{i,0}+zC_{i,1}$ is independent uniform across parts. In every second child, multiply the first $s$ columns of its left factor by $z^{[p]}$ and the first $s$ columns of its right factor by the inverse. The last $s$ columns of its right factor remain unchanged. This preserves the joint law by Lemma~\ref{lem:uniform_triples}, since the triples are independent. The change has exactly the effect of multiplying all pre-power speeds there by $z$. The event $z=0$ costs at most $1/Q$.

Insert independent intercepts $X_j$ for all matrices by Lemma~\ref{lem:shift}, with shifts $(X_j)^{[p]}$ separately in the respective triples. Conditional on the triples before the shift, the graph coordinates are $t,\xi(t)$ and $Z_j=X_j+t B_j(z)$, with point function obtained by substituting
\[
                         M_j=W_j+\Phi_j(Z_j^{[p]}).
\]
This function is independent of $z$. All intercepts outside the time coordinate are uniform and independent. The joint slope vector is quadratic in the single scalar $z$, including the constant slopes for $\xi$. Apply the graph form of Lemma~\ref{lem:moment_quadratic}. Adding its constant and quadratic coefficients keeps those affine slopes and gives $C_{i(j),0}$ on the first child and $C_{i(j),1}$ on the second. These are exactly the independent speeds for $\mathcal P'$. Remove the intercepts $X_j$ by the same translation invariance after averaging over the triples. This proves the estimate, with one error term for the entire split.
\end{proof}

\section{The equations for SAT}\label{sec:sat_equations}
\subsection{A constant number of simultaneous values}
\begin{theorem}\label{thm:sat_equations}
Consider a 3-SAT formula with $m$ nonempty clauses, where $1\le m\le N$, and consecutively numbered occurring variables. Fix a positive integer $c$. Let $K$ be a finite field, let $a,d$ be positive integers with $a$ dividing $d$, and take $S\subseteq K$ of size $B\ge4$ with $B^c\ge2d+1$ and $B^d\ge16N$. Define
\[
 M:=(d+a+c+1)(B-1),\quad r:=d+a+2c+1,\quad n:=r+2,\quad d_1:=16M.
\]
There are seven public polynomial equations in $n$ coordinates with 24 unknown polynomials evaluated at that common point. A satisfying assignment gives a solution by polynomial identities over $K$ with unknowns of degree at most $d_1$.

Partition the first $d$ coordinates into consecutive blocks of size $a$. For each block $j$ take a polynomial map $\phi_j:K\to K^a$ whose image contains $S^a$. Replace that block by $\phi_j(Y_j)$ with one distinct scalar variable per block. If the resulting equations have a solution by identities over any field extension, with arbitrary polynomial unknowns in the $d/a+a+2c+3$ remaining variables, the formula is satisfiable. The same implication holds without replacing any blocks.

If the coordinate maps have degree at most $D\ge1$ and the unknowns after replacement have degree at most $H\ge d_1$, every residual has degree at most $\max(4H,2H+MD)$. Without replacement the bound is $4H$. The original equations are computable in time polynomial in $B^d$ and the costs of field representation and arithmetic.
\end{theorem}
\begin{proof}
Use the seven conditions of Lemma~\ref{lem:ideal_membership_conditions}, with the $r$ coordinates collectively named $Z$. Pad each generator list to length $r$ by zeros. In addition to $W,T,P$, take three unknowns $D_j,A_j,C_j$ per row. All 24 unknowns may depend on $(Z,u,v)$. For each $j$ impose
\begin{equation}\label{eq:row}
   u^rv^r F_j -
     D_j \sum_{i=1}^r u^{r-i}v^i g_{j,i}
        = u^{r+1}A_j+v^{r+1}C_j .
\end{equation}
For a satisfying assignment use $W,T,P$ independent of $u,v$, and the quotients $Q_{j,i}$ from Lemma~\ref{lem:division}. Define
$D_j:=\sum_{i=1}^r u^iv^{r-i}Q_{j,i}$. At $u^rv^r$ the terms cancel. All remaining monomials on the left have $u,v$-degrees summing to $2r$, so at least one exponent exceeds $r$. Divide each such monomial by the corresponding power on the right, giving $A_j,C_j$. Since $r\le M$, $\deg D_j\le5M+r$, $\deg F_j\le3M$ for these tables, and $\deg g_{j,i}\le M$, all honest degrees are at most $16M$.

Conversely extract the coefficient of $u^rv^r$ in Eq.~\eqref{eq:row}, before or after replacing the blocks. This takes the constant coefficients of $W,T,P$ in the last two variables and supplies the quotients $[u^iv^{r-i}]D_j$. The right side supplies zero. Thus the constant coefficients solve the seven conditions of Lemma~\ref{lem:ideal_membership_conditions}, giving satisfiability.

The public coefficients in $F_j$ use only the slot coordinate outside the replaced blocks. With unknowns of degree at most $H$, we have $\deg F_j\le3H$ and each generator has degree at most $MD$ after replacement. The three degree bounds in Eq.~\eqref{eq:row} are $3H+2r$, $H+r+MD$ and $H+r+1$, yielding the claim. The grid tables, routing, interpolation and polynomial arithmetic use $O(d)$ variables of individual degrees polynomial in $B$, since $a\le d\le B^c$. The operation count is $B^{O_c(d)}$.
\end{proof}

\subsection{Boolean clauses and routing}
\begin{lemma}\label{lem:exact_one_reduction}
There is a reduction to at most $16N$ variables and $16N$ positive
exact-one clauses, each on three distinct variables. Exact-one means
that precisely one of the three Boolean variables is true.
\end{lemma}
\begin{proof}
For new bits $h_0,a_0,b_0,c_0$ impose $(h_0,a_0,b_0)$,
$(h_0,b_0,c_0)$ and $(h_0,c_0,a_0)$. These force $h_0=1$ and
$a_0=b_0=c_0=0$. Indeed $h_0=0$ would require all three pair sums
among the others to be one. Represent each variable by two bits for
the two polarities, forming an exact-one triple with $a_0$.
Pad nonempty short input clauses by repeating a literal. For each
clause use one fresh exact-one selector triple $(p_1,p_2,p_3)$.
For each position $j$ impose $(p_j,\overline{\lambda}_j,z_j)$ with the
opposite literal indicator and a fresh bit. A selected literal must
be true. Any one true literal can be selected and the slack bits
then exist. With $n_{\mathrm{occ}}\le 3m$ occurring input variables, the totals are at most
$4+2n_{\mathrm{occ}}+6m\le 4+12N$ variables and $3+n_{\mathrm{occ}}+4m\le 3+7N$ clauses.
\end{proof}

\begin{lemma}\label{lem:route}
For $S$ of size $B$, any permutation of $S^a$ is a composition of $2a-1$ permutations,
each changing at most one prescribed coordinate. The sequence of
coordinate indices depends only on $a$. The permutations can be
found in time polynomial in $B^a$.
\end{lemma}
\begin{proof}
For $a=1$ use the permutation itself. Write the input and output words
as a first symbol and a suffix. For every input draw an edge from its
input suffix to its output suffix in a bipartite multigraph. Each
vertex has degree $B$. A set of vertices on one side has at least its
size in neighbors by counting incident edges, so a perfect matching
exists. Repeatedly remove a perfect matching to color all edges with
$B$ colors, with each color occurring once at each vertex. Matchings
can be found by augmenting paths.

Change each first symbol to its edge color. For each color the
associated suffix map is a permutation. Apply the induction hypothesis
within every color simultaneously, using the same sequence of suffix
coordinates. Finally change the color to the prescribed output symbol
for that output suffix. The two end maps are permutations on each
fiber. The length is $1+(2a-3)+1$, and at each depth the subproblems
partition the words, giving polynomial time.
\end{proof}

\subsection{Seven conditions at a common point}
\begin{lemma}\label{lem:ideal_membership_conditions}
Under Theorem~\ref{thm:sat_equations}, the seven ideal membership conditions below imply satisfiability, including after the stated block replacement. Conversely a satisfying assignment gives the original conditions with $W,T,P$ of degree at most $M$. Every generator has degree at most $M$ before replacement and each list has at most $r$ generators.
\end{lemma}
\begin{proof}
Index the exact-one clauses from Lemma~\ref{lem:exact_one_reduction} by $x\in S^d$,
repeating clauses if needed. Fix three distinct symbols $s_1,s_2,s_3\in S$.
The address $\xi=(x,s_j)$ represents occurrence $j$ of clause $x$.
Other addresses are unused. Permute occurrences by cycling all copies
of each variable, fixing unused addresses. By Lemma~\ref{lem:route}
this permutation is realized in $2d+1$ steps, each changing one
coordinate of the address. Pad with identity steps to length $B^c$.
Index the steps by $i\in S^c$ in a cyclic order starting at $i_0$,
with successor $\sigma(i)$. Write $\pi_i$ for the permutation at step $i$.

Let $X$ denote the $d+1$ address coordinates, $X'$ the first $d$, $I,J$ two tuples of $c$ time variables each and $R$ a tuple of $a$ coordinates. These give $r$ coordinates in all. Use the blocks in Theorem~\ref{thm:sat_equations} together with the singleton slot block $\{d+1\}$. Designate the block containing the coordinate edited at step $i$ as active, choosing any coordinate for identity steps. Define $L_i(\xi)$ to be the entire active block of $\xi$, padding the singleton by $a-1$ fixed copies of $s_1$. Define $U_i(\xi):=L_i(\pi_i(\xi))$. Interpolate these tables on $S^{d+1}\times S^c$ to get $L(X,I),U(X,I)$. On $S^c$ interpolate $\sigma(I)$ and the indicators $e_l(I)$ of membership of coordinate $l$ in the active block.

Define $V(z):=\prod_{s\in S}(z-s)$. For a tuple $Z$ write $V(Z)$ or $\mathcal V(Z)$ for the list of its coordinate vanishers. A tuple difference in a generator list denotes all its entries. Write $L_s$ for the univariate grid basis polynomial at $s$ and define
\[
                B_0(T):=\prod_{j=1}^3(T-L_{s_j}(X_{d+1})).
\]

Each row of the table requires that the middle entry be a polynomial
combination of the generators on the right.
\begin{center}
\small
\renewcommand{\arraystretch}{1.19}
\begin{tabular}{@{}cll@{}}
\toprule
$j$ & $F_j$ & Generators $g_{j,l}$ \\ \midrule
0 & $W(W-1)$ & $\mathcal V(X), V(I)$\\
1 & $T(T-1)$ & $\mathcal V(X), V(J)$\\
2 & $W-T$ & $\mathcal V(X), V(I), J-I$\\
3 & $P(P-1)$ & $V(I), V(R), (1-e_l(I))V(X_l)\ \text{for }1\le l\le d+1$\\
4 & $P-W$ & $\mathcal V(X), V(I), R-U(X,I)$\\
5 & $P-T$ & $\mathcal V(X), V(I), R-L(X,I), J-\sigma(I)$\\
6 & $B_0(W)$ & $\mathcal V(X'), I-i_0$\\
\bottomrule
\end{tabular}
\end{center}
Row 5 has $d+1+c+a+c=r$ generators. The other lists are shorter. The interpolants $U,L$ have degrees at most $(d+c+1)(B-1)$, and $c(B-1)+B\le M$ bounds the indicator products.

After replacement fix one preimage under $\phi_j$ of each grid block in $S^a$ for each $j$. Use these choices whenever a grid address is specified. Without replacement evaluate the address directly. Row 0 makes $W$ at grid address $\xi$ and $I=i$ identically a bit in $J,R$, since a polynomial ring over a field is an integral domain. Row 1 does the same for $T$ at $J=i$, and row 2 identifies the two bits. Write their common value as $w(\xi,i)$.

Fix $I=i$, all inactive blocks on the grid and $R\in S^a$. Every generator in row 3 vanishes identically while the entire active block is left free. In the replaced system this leaves its scalar $Y_j$ free, or the slot variable if the singleton is active. Thus $P$ is identically a bit in those free variables and $J$. Take $R=U_i(\xi)$ and use row 4 at $\xi$ to obtain $w(\xi,i)$. Change the address to $\pi_i(\xi)$, using its chosen preimage. The inactive blocks are unchanged and $R=L_i(\pi_i(\xi))$. Hence the same bit equals $w(\pi_i(\xi),\sigma(i))$ by row 5 at $J=\sigma(i)$. This yields
\[
                    w(\xi,i)=w(\pi_i(\xi),\sigma(i)).
\]
After all steps the time is again $i_0$. Each variable therefore has a consistent bit on all its occurrences. At each fixed grid clause and $I=i_0$, row 6 is an identity in the slot variable and the remaining free coordinates. One factor of $B_0(W)$ must vanish identically. Evaluation at the three slots gives exactly one true occurrence, proving satisfiability.

Conversely start with the satisfying occurrence bits at $i_0$, taking zero at unused addresses. Transport along the permutations. The final table agrees with the starting one since the full permutation cycles copies of each variable. Interpolate $w(\xi,i)$ in $X,I$ to give $W$, and use the same polynomial with $J$ in place of $I$ for $T$. At step $i$ replace the whole active block of $\xi$ by $R$, ignoring dummy entries in the singleton case, to obtain $\xi'$. Take as the table for $P$ the bit $w(\xi',\sigma(i))$. Interpolate in the inactive coordinates and $R$, then in $I$. There are at most $d+a+c$ interpolation coordinates for $P$, and $d+c+1$ for $W,T$. Their degrees are at most $M$. The seven expressions vanish on their prescribed slices, including row 6 because the unused slots start at zero. Lemma~\ref{lem:division} gives the required representations.
\end{proof}

\begin{lemma}\label{lem:division}
For the interpolated tables satisfying the slice identities in the proof of Lemma~\ref{lem:ideal_membership_conditions}, each
$F_j$ has a representation before replacement $\sum_l g_{j,l} Q_{j,l}$ with every quotient
of degree at most $5M$.
\end{lemma}
\begin{proof}
First fix the coordinates with ordinary vanishing generators to
their grid values. In row 3 fix only $I$ at this stage. In each
slice the remaining nonzero generators are monic univariate grid
vanishers or linear factors prescribing distinct coordinates at
constants. In row 3 all generators for the active block disappear and every other indicator multiplier becomes one. In rows 4 and 5 the address and time $I$ have already been fixed, so $U,L,\sigma$ are constants on the slice. In row 6 divide by $I-i_0$ with the slot variable free.

Divide on each slice by these remaining generators. The remainder
vanishes by the stated slice identities and uniqueness of grid
interpolation in the restricted variables, with coefficients in the
polynomial ring of free variables. The starting degree is at most
$3M$ and monic division does not increase it. Use zero quotients
for inactive generators. Interpolate the slice quotients over the
initially fixed coordinates. This adds at most $M$ to the degree.
Subtract the resulting multiples of the original generators.
The remainder has degree at most $5M$ and vanishes on the grid of the
initial coordinates for every formal value of the others. Monic
division by their ordinary grid vanishers finishes the representation
with the stated degree bound.
\end{proof}

\newpage
\bibliographystyle{alpha}
\bibliography{ref}

\section*{Acknowledgements and AI Disclosure}
The author started using AI to work on the Unique Games Conjecture (UGC) in late July 2026. Around October 6, 2026, OpenAI released the proof of the UGC, and the author then switched to the problem in this paper. This work is a byproduct of the author's attempt to solve the P vs. NP problem. The initial construction for the first version of this draft was obtained on November 30, 2026. The first version of this draft was completed on December 11, 2026, and uses 4 queries. That version can be found here (https://zenodo.org/records/25401772). This is the second version, which uses 3 queries. The initial construction for this version was obtained on December 14, and the draft was completed on December 21, 2026. The AI tools used in preparing this draft were GPT Codex 5.6/6.0 and Claude 5.0/5.1. The initial construction was found entirely by AI, and the idea for improving it came from the author. Part of the iterative/recursive idea came from the proof of the KLS conjecture \cite{sz26_kls}, work on bin-packing hardness \cite{s26_bp} and linear programming \cite{s26}, and the proof of the modified log-Sobolev conjecture \cite{sz26_mls}. The title, abstract and Section 1 of this paper are written by human author. The author also used AI tools to improve the presentation of the paper, including its language and grammar, and to find relevant PCP papers in the literature. All of the proofs in this paper have been carefully rewritten by humans. All of the proofs have been verified by humans and different AI models. The author takes full responsibility for the correctness of the entire paper.

\end{document}